\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{enumitem}
\definecolor{ink}{HTML}{184D63}
\definecolor{dualc}{HTML}{B4472E}
\definecolor{tilec}{HTML}{CFE0E8}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Critical random-cluster loops with free boundary conditions converge to nested CLE in Jordan domains},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, free boundary conditions, conformal loop ensemble, scaling limit, fuzzy Potts model}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Hh}{\mathbb H}
\newcommand{\Disk}{\mathbb D}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\free}[1]{\phi^0_{#1}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\CLE}{\mathrm{CLE}}
\newcommand{\Gb}{\Gamma^{\partial}}

\newcommand{\cG}{\mathcal G}
\newcommand{\cC}{\mathcal C}
\newcommand{\cS}{\mathcal S}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\setlist{itemsep=1.5pt,topsep=3pt,parsep=1pt}
\title{\bfseries Critical random-cluster loops with free boundary\\ conditions converge to nested CLE in Jordan domains}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 23, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25577435}}
\begin{document}
\maketitle
\begin{abstract}
We consider the critical random-cluster model on the square lattice with cluster weight \(1\le q<4\) and free boundary conditions in a bounded Jordan domain, whose boundary can be arbitrarily rough. We show that the boundaries of the open clusters converge to a nested conformal loop ensemble \(\CLE_\kappa\) with \(\kappa=4\pi/\arccos(-\sqrt q/2)\), and that the loops which touch the boundary converge jointly with the other loops. This is a conjecture of Sheffield, in a form stated by K\"ohler-Schindler and Lehmkuehler. Together with their work and that of Liu, Sun, Yu and Zhuang it gives arm exponents of the fuzzy Potts model, for example the bichromatic one-arm exponent \(4/135\) of the three-state Potts model. Together with a formula of Ang, Sun, Yu and Zhuang it gives the limit of the probability that the outermost cluster around a point touches the boundary. The input is a theorem on the loops in the whole plane from a recent preprint of OpenAI. It is not yet refereed, and a public audit disputes its proof. We take the theorem as given. To pass from the plane to a domain we compare the free measure with the measures in two domains cut out of the plane by loops. Near the boundary we use only crossing estimates, which hold uniformly in rough domains.
\end{abstract}

\section{Introduction}

\subsection{Result}

Let \(1\le q<4\). We consider the random-cluster model with cluster weight \(q\) on the square lattice at the critical point \(p_c=\sqrt q/(1+\sqrt q)\), and set
\[
\kappa=\frac{4\pi}{\arccos(-\sqrt q/2)}\in(4,6].
\]

\paragraph{Discrete domains.} Let \(\lambda\) be a simple loop of nearest-neighbour edges in \(\delta\Z^2\). The \emph{discrete domain} with boundary loop \(\lambda\) is the graph of all edges enclosed by \(\lambda\), the edges of \(\lambda\) included. Let \(D\) be a bounded Jordan domain. Discrete domains \(D_n\) in \(\delta_n\Z^2\) with boundary loops \(\lambda_n\) \emph{converge to} \(D\) if \(\delta_n\to0\) and \(d(\lambda_n,\partial D)\to0\). Here \(d\) is the distance of closed curves,
\[
d(\ell,\ell')=\inf_{\theta}\,\sup_{t}|\ell(t)-\ell'(\theta(t))|,
\]
with the infimum over homeomorphisms \(\theta\) of the circle. We make no further assumption on \(\partial D\) or on \(\lambda_n\).

\paragraph{Loops.} Given a configuration on \(D_n\), replace each vertex by a square of side \(\delta_n/2\) centred at it, and each open edge by the square of the same size centred at its midpoint. The union over an open cluster is a closed connected set. Its \emph{outer boundary} is the boundary of the unbounded component of the complement, and its \emph{inner boundaries} are the boundaries of the bounded components. Let \(\Gamma_n\) be the collection of all outer and inner boundaries, and \(\Gb_n\) the collection of the outer boundaries of clusters which contain a vertex of \(\lambda_n\). Collections of loops are compared by the \emph{matching distance}: it is at most \(\varepsilon\) if there is a bijection between a part of one collection and a part of the other such that matched loops have distance at most \(\varepsilon\) and all unmatched loops have diameter at most \(\varepsilon\).

All results of this paper rest on a theorem of the preprint \cite{OAI} on the loops in the whole plane, which is discussed below.

\begin{theorem}\label{th:main}
Let \(1\le q<4\), and let the discrete domains \(D_n\) converge to the bounded Jordan domain \(D\). Consider the critical random-cluster model on \(D_n\) with free boundary conditions. Let \(\Gamma\) be a nested \(\CLE_\kappa\) in \(D\) and \(\Gb\) the collection of its loops which meet \(\partial D\). Then
\[
(\Gamma_n\setminus\Gb_n,\ \Gb_n)\ \longrightarrow\ (\Gamma\setminus\Gb,\ \Gb)
\]
in distribution, for the matching distance in each coordinate.
\end{theorem}

This is Conjecture~2.8 of K\"ohler-Schindler and Lehmkuehler \cite{KSL} for \(1\le q<4\), with their definitions. They write that the conjecture appears first in this form in the work of Sheffield \cite{She09}. A similar conjecture, without the second coordinate, is Conjecture~3.1 of Liu, Wu and Zhuang \cite{LWZ}. For \(q=2\) the result is known by the work of Smirnov \cite{Smi10} and of Kemppainen and Smirnov \cite{KS19,KS16}. For \(q=4\) convergence to \(\CLE_4\) is proved in \cite{ADHLM}.

The proof uses Theorem~1.1(ii) of the preprint \cite{OAI}: for \(1\le q<4\) the loops of the critical model in the whole plane converge to the nested whole-plane \(\CLE_\kappa\). This preprint has not been refereed. We take the theorem as given. An AI-assisted check of its proof, which took the published results used there for granted, found several points that need repairs, none of which in our view affects the theorem. The main ones are the proof of Lemma~14.1 there, where the printed references form a circle which an estimate in the same proof removes, and some steps in Section~9 which are not written out.

A public audit \cite{Jardine}, carried out with AI agents, concludes that the main theorem of \cite{OAI} is not established by the proof as written. It rates this finding critical, and reports that three further AI checks tried to refute it and did not. The objection concerns the power saving in (9.7) of \cite{OAI} (Section~9.3 there, Section~7.3 in the numbering of the audit), which is used to estimate mixed second differences of a certain function. According to the audit, its derivation never uses the differences. The same argument would then also bound the function itself, which contradicts other statements of \cite{OAI}, so that some step would have to be false. We considered this objection, again with AI assistance, and do not agree with it. The function contains two insertions. Each of them is a sum over the position of a marked step on a lattice path which starts at a boundary point \(p\). After taking differences only finitely many positions remain, all far from \(p\), and the path from \(p\) to them carries a plain string. So an insertion then costs only a constant. For the function itself the number of positions is of the order of the inverse mesh size. In the copies which are reflected an odd number of times the text gives no bound for this sum, because there the rule for deforming the path holds only in the other winding expansion. So the argument, as written, does not give a power saving for the function itself. The point is disputed, and all results of the present paper depend on it. Our check does not replace peer review.

Two remarks on the hypotheses. Convergence of the domains in the sense of Carath\'eodory is not enough: \(D_n\) could contain a second region, joined to the first by a narrow corridor, with loops of its own. The matching distance takes all loops of \(D_n\) into account. The theorem in \cite{ADHLM} for \(q=4\) is stated for convergence in the sense of Carath\'eodory, with another distance, for collections of loops in \(D\), and it does not treat separately the loops which touch the boundary. If all loops of \(D_n\) are counted, the same example shows that a stronger convergence of the domains is needed there as well. The example does not concern Jordan domains whose boundary loops converge as above, and we cite the theorem only for these. In a square, planar duality exchanges free and wired boundary conditions, so there the theorem also gives the limit for the wired model, with the boundary edges taken as open. For other domains we consider only free boundary conditions.

\paragraph{Change since version 1.} In the reply to the audit, a remark on the cost at \(p\) in (9.7) is removed, because it is not a separate reason, and a sentence on the further checks of the audit is added. The remark on Lemma~14.1 of \cite{OAI} now says that its proof contains the estimate which removes the circle. The remark on the theorem in \cite{ADHLM} is corrected. The theorems and proofs are the same.

\subsection{Consequences}

\begin{corollary}\label{co:touch}
In the setting of Theorem~\ref{th:main} let \(o\in D\). The probability that the outermost open cluster which surrounds \(o\) contains a vertex of \(\lambda_n\) converges to
\begin{equation}\label{eq:touch}
1-\frac{\sin\bigl(\pi(\frac\kappa4+\frac8\kappa)\bigr)}{\sin\bigl(\pi\,\frac{\kappa-4}{4}\bigr)} .
\end{equation}
\end{corollary}

Here a cluster surrounds \(o\) if its outer boundary does. The expression \eqref{eq:touch} is the probability that the outermost loop of \(\CLE_\kappa\) around \(o\) meets the boundary \cite[Theorem~1.1]{ASYZ}. It equals \(\frac12\) for \(q=1\), \(1-\frac1{\sqrt3}\approx0.423\) for \(q=2\), and about \(0.308\) for \(q=3\). The corollary needs the joint convergence in Theorem~\ref{th:main}.

In the fuzzy Potts model each open cluster is coloured red with probability \(r\) and blue otherwise, independently. For \(q\in\{2,3\}\) and \(r=1/q\) the red vertices are those with a given spin in the \(q\)-state Potts model.

\begin{corollary}\label{co:fuzzy}
Let \(1\le q<4\) and \(0<r<1\). For the critical fuzzy Potts model with parameters \(q\) and \(r\), the following results hold without the assumption that the random-cluster loops converge: the scaling limits of the interfaces in Jordan domains \cite[Theorems~4.1 and 4.2]{KSL}, the arm exponents in the plane for all colour sequences with at least two colours \cite[Theorem~1.1]{KSL}, the arm exponents in the half-plane with free boundary conditions for all colour sequences \cite[Theorem~1.2]{KSL}, and the one-arm exponent in the plane \cite[Theorem~1.2]{LSYZ}. In particular the bichromatic one-arm exponent of the critical three-state Potts model is \(\frac4{135}\) \cite[Corollary~1.4]{LSYZ}.
\end{corollary}

For the three-state Potts model with one spin against the other two, the exponent for \(2j\) arms of alternating type in the plane is \((36j^2-1)/60\), for example \(\frac7{12}\) for \(j=1\). Like Theorem~\ref{th:main}, these results still rest on \cite{OAI}. In \cite{KSL} the only assumption is Conjecture~2.8 for the value of \(q\) in question, for discrete domains and convergence as above. In \cite{LSYZ} the assumption is used through \cite[Theorem~4.2]{KSL}, in a square. We have not checked the proofs in these papers. The conjecture is also assumed in \cite{LWZ} for the mixing-rate exponent and the thermal exponents. For \(1<q<4\) these follow already from the theorem in the plane \cite{Mix}.

\subsection{Earlier work and idea of the proof}

The preprint \cite{OAI} also treats one interface in Jordan domains with Dobrushin boundary conditions. In a square with wired boundary conditions it identifies the limits of the loops that stay away from the boundary (its Section~15). For \(q=3\) and free boundary conditions in the standard square, Theorem~\ref{th:main} is in \cite{Square}, which builds on \cite{Side}. The present proof follows \cite{Square}. New are the estimates near a rough boundary, the extension to all \(1\le q<4\), and a shorter argument to match the loops.

Section~\ref{sec:compare} compares free measures in two domains \(A\subset B\): the total variation distance on a compact set \(K\) is controlled by the probabilities of one event, that an open circuit surrounds \(K\). In Section~\ref{sec:cut} we cut two domains out of the plane, one slightly smaller and one slightly larger than \(D\), along loops of the plane model. By the Markov property the measures in them are free, and by \cite{OAI} we know the limits of their loops. In both domains the probability of the circuit event has almost the same limit. So in \(D_n\) and in the smaller domain the configurations can be coupled to agree on compact subsets of \(D\).

This identifies all pieces of loops inside \(D\), but not how the pieces of a loop that touches \(\partial D\) are put together. Different collections of loops can consist of the same undirected pieces \cite[Proposition~7.1(iii)]{MSW}, \cite[Figure~2]{KSL}. Section~\ref{sec:wall} shows that a loop which comes close to the boundary touches it, and that in the limit no boundary point is visited twice. For domains with piecewise linear boundary the first statement was noted in \cite[p.~42]{KSL}, as a consequence of an exponent for three arms. In a rough domain no such exponent is available. We use instead that the crossing estimates of Duminil-Copin, Manolescu and Tassion \cite{DMT} hold for all quads, whatever the shape of their sides. In Section~\ref{sec:match} we match the pieces of loops together with their directions, and in Section~\ref{sec:glue} we show that the directed pieces determine the loops.

\section{Notation and inputs}\label{sec:inputs}

\subsection{The random-cluster model}

For a finite graph \(G\) and a partition \(\xi\) of a set of its vertices let \(\phi^\xi_G\) be the random-cluster measure with weight \(q\) and parameter \(p_c\), where vertices in the same class of \(\xi\) are identified. We write \(\free G\) without identifications and \(\phi^1_G\) if all boundary vertices are identified. We use the domain Markov property, positive association (FKG) and the monotonicity in the boundary conditions, see \cite{Grimmett}. In particular \(\free A\) is \(\free B\) conditioned on the edges of \(B\setminus A\) being closed, if \(A\subset B\).

The \emph{dual lattice} has a vertex at the centre of each cell of \(\delta\Z^2\). The dual edge \(e^*\) crosses \(e\) and is called open if \(e\) is closed. The dual of the critical model in the plane is a translate of the critical model. A path is called open, or dual-open, if all its edges are.

A \emph{discrete quad} is a discrete domain whose boundary loop is divided into four arcs \(\sigma_1,\sigma_2,\sigma_3,\sigma_4\), in this order. Let \(\mathrm{ext}(\sigma_1,\sigma_3)\) be the extremal distance between \(\sigma_1\) and \(\sigma_3\) in the interior of the boundary loop, so that \(\mathrm{ext}(\sigma_2,\sigma_4)=1/\mathrm{ext}(\sigma_1,\sigma_3)\).

\begin{theorem}[{\cite[Theorem~1.2]{DMT}}]\label{th:rsw}
Let \(1\le q<4\). For every \(M\) there is \(\eta>0\) such that the following holds for all discrete quads \(P\) and all boundary conditions \(\xi\). If \(\mathrm{ext}(\sigma_1,\sigma_3)\le M\), then \(\phi^\xi_P(\sigma_1\leftrightarrow\sigma_3)\ge\eta\). If \(\mathrm{ext}(\sigma_1,\sigma_3)\ge1/M\), then \(\phi^\xi_P(\sigma_1\leftrightarrow\sigma_3)\le1-\eta\).
\end{theorem}

All constants can depend on \(q\), and we do not say this each time. We write \(c\) and \(C\) for positive constants which depend only on \(q\), and can change from line to line. By Theorem~\ref{th:rsw} and FKG, in an annulus \(\{r<|x-z|_\infty<4r\}\) with \(r\ge C\delta\) there is an open circuit around \(z\) with probability at least \(c\), and with probability at least \(c\) there is no open path from the inner to the outer boundary, for all boundary conditions. The same holds for the dual model.

We shall often reveal some edges and compare the others with a free measure on a simpler graph.

\begin{lemma}\label{le:dom}
Let \(G\) be a finite graph, \(E\) a set of edges of \(G\), and \(S\) a set of vertices such that every edge of \(G\) outside \(E\) meets the edges in \(E\) only at vertices of \(S\). Let \(\mu\) be a random-cluster measure on the edges of \(E\) in which all vertices of \(S\) are identified, and possibly others. Then \(\free G(A)\le\mu(A)\) for every increasing event \(A\) which depends only on the edges in \(E\).
\end{lemma}

\begin{proof}
Condition \(\free G\) on the state of the edges outside \(E\). They can connect endpoints of edges of \(E\) only if these belong to \(S\). So the conditional measure on \(E\) has at most the vertices of \(S\) identified. Use the monotonicity in the boundary conditions.
\end{proof}

\subsection{Loops in the plane}\label{sec:tiles}

In the plane the loops have a symmetric description. The squares of side \(\delta/2\) centred at the vertices, at the dual vertices and at the midpoints of the edges tile the plane. Colour a tile primal if its centre is a vertex or the midpoint of an open edge, and dual otherwise. The loops are the boundaries between the primal and the dual region. At a corner of four tiles the tiles of a vertex and of a dual vertex are opposite, so the colours never form a checkerboard. Hence all loops are simple and disjoint, and the description does not change if the lattice and its dual are exchanged. On one side of a loop there are tiles of an open cluster and on the other side tiles of a dual-open cluster. We say that these clusters are \emph{adjacent} to the loop.

A loop \(\ell\) \emph{surrounds} a point \(z\notin\ell\) if its winding number around \(z\) is not zero. It surrounds a set if it surrounds each of its points, and it surrounds another loop if that loop is contained in the closure of the set of points which it surrounds. For \(z\notin\ell\) let \(U_z(\ell)\) be the component of \(\C\setminus\ell\) that contains \(z\).

\subsection{Conformal loop ensembles}

Conformal loop ensembles were introduced by Sheffield \cite{She09}, who constructs them from a branching SLE. For \(4<\kappa<8\) the continuity of the loops and the conformal invariance of their law follow from \cite{She09} together with results of Miller and Sheffield on SLE \cite{MS1,MS3,MS4}, see \cite[Section~1]{GMQ}. We use the following facts for \(4<\kappa<8\). The nested \(\CLE_\kappa\) in a simply connected domain is defined by conformal invariance. Fact \ref{C:chain} holds for the whole-plane \(\CLE_\kappa\) and for the nested \(\CLE_\kappa\) in a simply connected domain.

\begin{enumerate}[label=(C\arabic*)]
\item\label{C:plane} \cite[Theorem~1.1(ii)]{OAI}. For \(1\le q<4\) the loops of the critical model on \(\delta\Z^2\) converge in distribution to the nested whole-plane \(\CLE_\kappa\) as \(\delta\to0\), for the matching distance with respect to the spherical metric. In \cite{OAI} the loops are drawn on the medial lattice. The loops of Section~\ref{sec:tiles} correspond to them one to one, with distance at most \(C\delta\).
\item\label{C:chain} \cite[Section~2.3]{GMQ}, \cite[Section~2.5]{KSL}. There is a countable dense set of points \(z\) such that almost surely every loop surrounds one of them, and for each of them the following holds. No loop passes through \(z\). Of two loops around \(z\) one surrounds the other. If \(\ell'\) surrounds \(\ell\), then \(U_z(\ell)\subsetneq U_z(\ell')\). In the plane there are loops of arbitrarily small and arbitrarily large diameter around \(z\). Any fixed point can be included in this set. The strict inclusion follows from the construction of the loops \cite[Lemma~2.7]{GMQ}: after a loop around \(z\) the exploration branch towards \(z\) continues as a radial SLE in the component of \(z\), until it separates \(z\) from the boundary of this component. So the next loop around \(z\) has a point in the component.
\item\label{C:markov} \cite[Lemma~2.9]{GMQ}, \cite[Section~2.5]{KSL}. In the plane consider the exploration branch towards \(o\), where time is logarithmic capacity seen from \(o\). Fix a time \(t_0\), and let \(\gamma^*\) be the first loop around \(o\) whose part traced by the branch ends after \(t_0\). Given \(\gamma^*\), the loops which have a point in \(U_o(\gamma^*)\) form a nested \(\CLE_\kappa\) in this domain. For a nested \(\CLE_\kappa\) in a simply connected domain let \(\ell_1,\ell_2,\dots\) be the loops around \(o\), from the outside to the inside. Given \(\ell_1,\dots,\ell_k\), the loops which have a point in \(U_o(\ell_k)\) form a nested \(\CLE_\kappa\) in \(U_o(\ell_k)\), by the recursive definition of the nested \(\CLE_\kappa\). In both cases the loops in the new domain are uniform limits of closed curves inside this domain, so they surround only points of the domain. By the strict inclusion in \ref{C:chain} none of them is contained in the boundary of the domain.
\item\label{C:once} \cite[Remark~2.13]{KSL}. In a Jordan domain almost surely every boundary point is visited at most once, all loops and all times counted together.
\end{enumerate}

Two consequences for the nested \(\CLE_\kappa\) in a Jordan domain \(D\) are needed.

\begin{lemma}\label{le:cle}
Almost surely no loop of \(\Gamma\) contains an arc of \(\partial D\), and no loop of \(\Gamma\) which meets \(\partial D\) is surrounded by another loop of \(\Gamma\).
\end{lemma}

\begin{proof}
Suppose first that with positive probability a loop \(\ell\) contains all of \(\partial D\). By \ref{C:once} the set of times at which it is on \(\partial D\) is mapped homeomorphically onto \(\partial D\). So this set is a circle inside the parameter circle, hence all of it, and \(\ell\subset\partial D\). In the setting of \ref{C:markov} the image of \(\ell\) under a conformal map from \(D\) to \(U_o(\gamma^*)\) is contained in the boundary of this domain, a contradiction.

By conformal invariance we can replace \(D\) by the half-plane, with boundary \(\R\cup\{\infty\}\). The probability that some loop contains \([-R,R]\) does not depend on \(R\). These events decrease in \(R\). On their intersection the same loop occurs for all \(R\), because by \ref{C:once} only one loop passes through \(0\). It contains the whole boundary. So all these events have probability \(0\), and by translation the same holds for every interval with rational endpoints.

Let \(\ell\) meet \(\partial D\) at \(x\), and suppose that \(\ell'\ne\ell\) surrounds \(\ell\). By \ref{C:once} \(x\notin\ell'\). So \(\ell'\) has constant winding number near \(x\), and this number is \(0\) because there are points outside \(\cl D\) near \(x\). Then \(x\) is not in the closure of the set surrounded by \(\ell'\), a contradiction.
\end{proof}

\section{A comparison of free measures}\label{sec:compare}

Call a finite subgraph \(A\) of \(\delta\Z^2\) \emph{filled} if it contains all edges of \(\delta\Z^2\) which are enclosed by a simple circuit of \(A\). Discrete domains are filled. For a compact connected set \(K\) let \(\cC_A(K)\) be the event that there is a simple circuit of open edges of \(A\) which surrounds \(K\).

\begin{lemma}\label{le:ratio}
Let \(A\subset B\) be finite subgraphs of \(\delta\Z^2\), with \(A\) filled. Let \(K\) be compact and connected with \(\free A(\cC_A(K))>0\), and let \(\mu\) and \(\nu\) be the laws of the configuration on the edges contained in \(K\) under \(\free A\) and \(\free B\). Then
\[
\|\nu-\mu\|_{\mathrm{TV}}\le\frac{\free B(\cC_B(K))}{\free A(\cC_A(K))}-1 .
\]
\end{lemma}

This holds for all \(q\ge1\) and all edge parameters. A related comparison is in \cite[Lemma~2.3]{OAI}.

\begin{proof}
Let \(F\) be the set of edges in \(K\), and \(\mathcal H\) the event that all of them are open. If two configurations on \(F\) differ in one edge, then this edge has a larger conditional probability to be open under \(\free B\) than under \(\free A\), by monotonicity. So \(\nu(\xi)/\mu(\xi)\) is increasing in \(\xi\), and its maximum is \(\rho=\free B(\mathcal H)/\free A(\mathcal H)\). Hence \(\|\nu-\mu\|_{\mathrm{TV}}=\sum_\xi(\nu(\xi)-\mu(\xi))_+\le\rho-1\).

Let \(\gamma\) be a simple circuit of \(A\) around \(K\), and \(O_\gamma\) the event that it is open. Given \(O_\gamma\), the edges strictly inside \(\gamma\) have the same law under \(\free A\) and \(\free B\), because \(A\) contains all of them. So \(\free A(\mathcal H\mid O_\gamma)=\free B(\mathcal H\mid O_\gamma)\). By monotonicity \(\free B(O_\gamma\mid\mathcal H)\ge\free A(O_\gamma\mid\mathcal H)\). By Bayes' formula
\begin{equation}\label{eq:bayes}
\frac{\free B(O_\gamma)}{\free A(O_\gamma)}=\rho\,\frac{\free B(O_\gamma\mid\mathcal H)}{\free A(O_\gamma\mid\mathcal H)}\ge\rho .
\end{equation}

If two open circuits of \(A\) surround \(K\), there is one in their union which is contained in the closed interiors of both. Indeed, if they have at most one common vertex, one of them lies in the closed interior of the other. Otherwise their union is a \(2\)-connected plane graph, and the face which contains \(K\) is bounded by such a circuit. So on \(\cC_A(K)\) there is a unique innermost open circuit of \(A\) around \(K\). Given \(O_\gamma\), the event that \(\gamma\) is innermost depends only on the edges inside \(\gamma\), and has the same conditional probability under both measures. By \eqref{eq:bayes} the event that \(\gamma\) is the innermost circuit is at least \(\rho\) times as likely under \(\free B\) as under \(\free A\). Sum over \(\gamma\) to get \(\free B(\cC_A(K))\ge\rho\,\free A(\cC_A(K))\), and use \(\cC_A(K)\subset\cC_B(K)\).
\end{proof}

\section{Domains cut out of the plane}\label{sec:cut}

\subsection{The cut}

Fix \(o\in D\). Let \(\varphi\) be a conformal map from the unit disk \(\Disk\) onto \(D\) with \(\varphi(0)=o\), and \(\varphi^+\) one from \(\{|w|>1\}\cup\{\infty\}\) onto the complement of \(\cl D\) in the sphere with \(\varphi^+(\infty)=\infty\). Both extend to homeomorphisms of the closures. For \(0<s<1\) let \(V_{-s}\) be the interior of the Jordan curve \(\varphi(\{|w|=1-s\})\), and \(V_s\) the interior of \(\varphi^+(\{|w|=1+s\})\). These domains increase in \(s\in(-1,1)\setminus\{0\}\), and \(\cl{V_{-s}}\subset D\), \(\cl D\subset V_s\) for \(s>0\). For \(0<t<1\) let \(K_t=\varphi(\{|w|\le t\})\).

For small \(\sigma>0\) we use the two \emph{collars} \((s,s')=(-2\sigma,-\sigma)\) and \((s,s')=(\sigma,2\sigma)\), the inner and the outer one. Consider the critical model in the plane at mesh \(\delta=\delta_n\). Let \(L_n\) be the outermost loop around \(o\) which is contained in \(V_{s'}\), and let \(\cG_n\) be the event that \(L_n\) exists and surrounds \(\cl{V_s}\).

\begin{lemma}\label{le:cut}
\begin{enumerate}[label=(\alph*)]
\item For each collar \(\liminf_n\Prob(\cG_n)>0\).
\item On \(\cG_n\) there is a filled graph \(A_n\subset\delta\Z^2\) such that the following holds after a translation of the plane by \(0\) or by \((\frac\delta2,\frac\delta2)\). Given \(L_n\) and the state of all edges which \(L_n\) crosses or which are outside \(L_n\), the plane loops strictly inside \(L_n\) are the loops of a configuration on \(A_n\) with law \(\free{A_n}\).
\item For large \(n\) one has \(A_n\subset D_n\) for the inner collar and \(D_n\subset A_n\) for the outer collar.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Take two disjoint closed annular regions in \(V_{s'}\setminus\cl{V_s}\), each surrounding \(\cl{V_s}\), the first inside the second. By Theorem~\ref{th:rsw} and FKG there is an open circuit around \(\cl{V_s}\) in the first region with probability bounded below. The same holds for a dual-open circuit in the second region, for all boundary conditions, and so given the state of the first region. Then the outer boundary of the cluster of the first circuit is contained in \(V_{s'}\) and surrounds \(\cl{V_s}\). So \(L_n\) exists and surrounds it.

(b) Suppose first that the cluster adjacent to \(L_n\) on the inner side is dual-open. If the tile of an edge touches \(L_n\) along a side from the inside, then on the other side there is the tile of an endpoint of the edge, which is outside \(L_n\), so \(L_n\) crosses the edge. Hence for a given loop \(\ell\) the event that \(L_n=\ell\) and \(\cG_n\) holds depends only on the edges crossed by \(\ell\) or outside \(\ell\). Let \(A_n\) be the graph of all vertices and edges strictly inside \(L_n\). All edges that join a vertex inside \(L_n\) to the outside are crossed by \(L_n\) and closed. So given the exterior the law on \(A_n\) is free. If the adjacent cluster on the inner side is open, apply this to the dual model, and translate its lattice to \(\delta\Z^2\). By Section~\ref{sec:tiles} the loops of the plane model strictly inside \(L_n\) are the loops of the configuration on \(A_n\). A simple circuit of \(A_n\) lies strictly inside \(L_n\), and so do all edges which it encloses. So \(A_n\) is filled.

(c) The boundary loops \(\lambda_n\) converge uniformly to \(\partial D\), which has positive distance from both collars.
\end{proof}

\subsection{Limits}

By \ref{C:plane} and Skorokhod's theorem we can assume that the plane loops converge almost surely. Consider loops around \(o\) of diameter bounded below, with limits \(\ell\) and \(\ell'\) such that \(\ell'\) surrounds \(\ell\). By \ref{C:chain} \(\ell\) has a point \(x\) in \(U_o(\ell')\), since otherwise \(U_o(\ell')\subset U_o(\ell)\). A path from \(x\) to \(o\) in \(U_o(\ell')\) does not meet the approximations of \(\ell'\) for large \(n\). So these surround the approximations of \(\ell\). Hence the order of the loops around \(o\) is preserved in the limit.

For a loop around \(o\) there is one value of \(s'\) at which it begins to be contained in \(V_{s'}\), and one value of \(s\) at which it ceases to surround \(\cl{V_s}\). For the \(k\)-th loop around \(o\), in some measurable enumeration, the laws of these two values have at most countably many atoms. So for all \(\sigma\) outside a countable set almost surely no loop is critical for the collars. We only use such \(\sigma\). Let \(L\) be the outermost loop around \(o\) of the whole-plane \(\CLE_\kappa\) that is contained in \(V_{s'}\), and \(\cG\) the event that it surrounds \(\cl{V_s}\). Since no loop is critical, a limit of loops contained in \(V_{s'}\) is contained in \(V_{s'}\). Since the order is preserved, it follows that \(L_n\) converges to \(L\), and that \(\mathbf 1_{\cG_n}\to\mathbf 1_{\cG}\) almost surely. By Lemma~\ref{le:cut}(a) \(\Prob(\cG)>0\).

\begin{lemma}\label{le:markov}
On \(\cG\), given \(L\), the loops which have a point in \(U_o(L)\) form a nested \(\CLE_\kappa\) in \(U_o(L)\).
\end{lemma}

\begin{proof}
One cannot apply the first part of \ref{C:markov} to \(L\) itself, because the exploration branch does not know whether a loop will be contained in \(V_{s'}\) when it finishes its part of this loop. Take \(\gamma^*\) as in \ref{C:markov}. By scale invariance, and since \(\gamma^*\) does not pass through \(o\), the probability that \(\cl{V_{s'}}\subset U_o(\gamma^*)\) tends to \(1\) as \(t_0\to-\infty\). On this event no loop contained in \(V_{s'}\) surrounds or equals \(\gamma^*\), so \(L\) is the first of the loops \(\ell_1,\ell_2,\dots\) around \(o\) in \(U_o(\gamma^*)\) which is contained in \(V_{s'}\). Whether \(L=\ell_k\) is determined by \(\ell_1,\dots,\ell_k\), and whether \(\cG\) holds depends only on \(L\). The second part of \ref{C:markov} gives the claim on this event, and we let \(t_0\to-\infty\).
\end{proof}

So on \(\cG\) these loops are the images of a nested \(\CLE_\kappa\) in \(D\), with the law of \(\Gamma\) and independent of \(L\), under the conformal map
\[
f\colon D\to U_o(L),\qquad f(o)=o,\quad f'(o)>0 .
\]
The boundary of \(U_o(L)\) is locally connected, since \(L\) is a closed curve. So \(f\) extends continuously to \(\cl D\).

\begin{lemma}\label{le:kernel}
Let \(\sigma_k\to0\), and let \(U_k\) be simply connected domains with \(V_{-2\sigma_k}\subset U_k\subset V_{2\sigma_k}\). Let \(f_k\colon D\to U_k\) be conformal with \(f_k(o)=o\), \(f_k'(o)>0\). Then \(f_k\) and \(f_k^{-1}\) converge to the identity, uniformly on compact subsets of \(D\).
\end{lemma}

\begin{proof}
By Carath\'eodory's kernel theorem it is enough that every subsequence of \((U_k)\) has kernel \(D\) with respect to \(o\). The kernel contains \(D\). It is a connected open subset of \(\bigcap_kV_{2\sigma_k}=\cl D\), and the interior of \(\cl D\) is \(D\), since \(D\) is a Jordan domain.
\end{proof}

Let \(\ell_1\) be the outermost loop of \(\Gamma\) around \(o\), and \(u(t)=\Prob(K_t\subset U_o(\ell_1))\). This is a decreasing function of \(t\in(0,1)\).

\begin{lemma}\label{le:circuit}
Let \(t\) be a continuity point of \(u\). For both collars
\[
\lim_{\sigma\to0}\limsup_{n\to\infty}\bigl|\E\bigl[\free{A_n}(\cC_{A_n}(K_t))\bigm|\cG_n\bigr]-u(t)\bigr|=0 .
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{le:cut}(b) the expectation is the probability, given \(\cG_n\), that \(\cC_{A_n}(K_t)\) occurs in the configuration on \(A_n\). Let \(L_n'\) be the outermost loop around \(o\) strictly inside \(L_n\). It is the outer boundary of a cluster of the configuration on \(A_n\). If it surrounds \(K_{t'}\) with \(t'>t\), then for large \(n\) the closed walk along the outer boundary of this cluster stays within distance \(\delta\) of \(L_n'\) and has nonzero winding number around \(K_t\). So it contains a simple open circuit around \(K_t\). Conversely, if there is an open circuit around \(K_t\) in \(A_n\), then the outer boundary of its cluster surrounds \(K_t\), and so does \(L_n'\). Taking the translation in Lemma~\ref{le:cut} into account, we get for \(t''<t<t'\) and large \(n\)
\[
\{L_n'\text{ surrounds }K_{t'}\}\subset\cC_{A_n}(K_t)\subset\{L_n'\text{ surrounds }K_{t''}\}.
\]
By the preservation of the order, \(L_n'\) converges to the outermost loop around \(o\) that has a point in \(U_o(L)\) and is not \(L\), and this is \(f(\ell_1)\). If \(L_n'\) surrounds \(K_{t''}\) for infinitely many \(n\), then \(K_\tau\subset f(U_o(\ell_1))\) for all \(\tau<t''\). If \(K_{\tau}\subset f(U_o(\ell_1))\) for some \(\tau>t'\), then \(L_n'\) surrounds \(K_{t'}\) for large \(n\). By Lemma~\ref{le:kernel}, for every \(\eta>0\) and small \(\sigma\), \(K_{\tau-\eta}\subset f^{-1}(K_\tau)\subset K_{\tau+\eta}\) for all \(\tau\) near \(t\). So all limits lie between \(u(t+2\eta)\) and \(u(t-2\eta)\).
\end{proof}

\subsection{Agreement on compact sets}

\begin{proposition}\label{pr:agree}
Let \(K\subset D\) be compact and \(\eta>0\). For all small \(\sigma\) and all \(n\ge n_0(\sigma)\) the following holds for the inner collar. The plane model conditioned on \(\cG_n\) can be coupled with a configuration \(\omega_n\) on \(D_n\) such that \(\omega_n\) has law \(\free{D_n}\), and such that with probability at least \(1-\eta\) it agrees with the configuration on \(A_n\) at all edges contained in \(K\).
\end{proposition}

\begin{proof}
Choose a continuity point \(t\) of \(u\) with \(K\subset K_t\). Write \(A_n^-\) and \(A_n^+\) for the graphs of the inner and of the outer collar. By Theorem~\ref{th:rsw} and FKG \(\free{A_n^-}(\cC(K_t))\ge c_t>0\) for small \(\sigma\) and large \(n\). By Lemma~\ref{le:ratio} and Lemma~\ref{le:cut}(c) the total variation distance on the edges in \(K_t\) between \(\free{A_n^-}\) and \(\free{D_n}\) is at most
\[
c_t^{-1}\bigl(\free{D_n}(\cC(K_t))-\free{A_n^-}(\cC(K_t))\bigr).
\]
The circuit event is increasing, so \(\free{D_n}(\cC(K_t))\le\free{A_n^+}(\cC(K_t))\) for every realization of \(A_n^+\). Take expectations. By Lemma~\ref{le:circuit} the expected distance is as small as we like for small \(\sigma\) and large \(n\). Now use, given \(A_n^-\), a maximal coupling on the edges in \(K_t\), and draw the other edges from their conditional laws.
\end{proof}

\section{The boundary}\label{sec:wall}

In this section we consider only the model on \(D_n\). We write \(\delta=\delta_n\), \(\lambda=\lambda_n\), and \(o(1)\) for quantities that tend to \(0\) as \(n\to\infty\), uniformly in the configuration. Let \(Q_n\) be the closed region enclosed by \(\lambda\). The main results are Propositions~\ref{pr:contact} and \ref{pr:once}.

\subsection{Annuli, tightness and prescribed points}

Since the boundary condition is free, estimates in annuli do not depend on the position of the boundary.

\begin{lemma}\label{le:annulus}
Let \(z\in\C\), \(r\ge C\delta\), and let \(\mathbb A\) be the annulus \(\{r<|x-z|_\infty<4r\}\). Condition on the state of all edges of \(D_n\) that are not contained in \(\mathbb A\). Let \(X\) be the number of open clusters of the graph \(D_n\cap\mathbb A\) which contain a vertex within distance \(\delta\) of the inner boundary of \(\mathbb A\) and a vertex within distance \(\delta\) of the outer boundary. Then the conditional probability of \(\{X\ge k\}\) is at most \((1-c)^k\) for all \(k\ge1\).
\end{lemma}

\begin{proof}
Let \(A\) be the graph of all edges of \(\delta\Z^2\) in \(\mathbb A\). For a subgraph \(A'\subset A\) and any boundary condition \(\xi\) given by connections outside \(\mathbb A\), \(\phi^\xi_{A'}\) is \(\phi^\xi_A\) conditioned on the edges in \(A\setminus A'\) being closed, so it is dominated by \(\phi^1_A\). Under \(\phi^1_A\) the probability of a crossing is at most \(1-c\) by Section~\ref{sec:inputs}. With \(A'=D_n\cap\mathbb A\) this is the case \(k=1\). Now explore the clusters of the vertices near the inner boundary one after the other, each with all edges that meet it, until \(k\) crossing clusters are found. The other edges have a law \(\phi^\xi_{A'}\), where \(A'\) consists of the edges which do not meet the explored clusters. The boundary condition \(\xi\) is given by connections outside \(\mathbb A\) and through the explored clusters, and it identifies only vertices at the boundary of \(\mathbb A\). So the conditional probability of one more crossing cluster is at most \(1-c\).
\end{proof}

Next to each loop there are two walks. The corners of the tiles are the midpoints of the segments \([v,v^*]\) from a vertex to an adjacent dual vertex. If a loop passes through such a corner then \([v,v^*]\) crosses it there, and meets no other loop. Follow a loop from corner to corner. Two successive vertices \(v\) are equal or joined by an open edge. Two successive dual vertices \(v^*\) are equal or joined by a dual edge which crosses a closed edge or an edge that is not in \(D_n\). We call these walks the \emph{primal walk} and the \emph{dual walk} of the loop, or of an arc of it. They stay within distance \(\delta\) of the loop. Open and dual-open edges do not meet the loops.

\begin{lemma}\label{le:point}
For every \(d>0\),
\[
\lim_{r\to0}\ \limsup_{n\to\infty}\ \sup_{z\in\C}\ \Prob(\text{a loop of }\Gamma_n\text{ of diameter at least }d\text{ comes within distance }r\text{ of }z)=0 .
\]
\end{lemma}

\begin{proof}
On this event the primal walk of the loop crosses all annuli \(\{r'<|x-z|_\infty<4r'\}\) with \(2r\le r'\le d/16\), if \(n\) is large. Apply Lemma~\ref{le:annulus} with \(k=1\) successively in \(c\log(d/r)\) disjoint annuli.
\end{proof}

\begin{lemma}\label{le:tight}
The collections \(\Gamma_n\) are tight for the matching distance. In a subsequential limit there are almost surely finitely many loops of diameter at least \(\varepsilon\), for every \(\varepsilon>0\), and any finite list of its loops is a limit of distinct loops of \(\Gamma_n\).
\end{lemma}

\begin{proof}
For \(d>0\) let \(N(d)\) be the largest number of arcs of loops of \(\Gamma_n\) which have disjoint interiors and diameter at least \(d\). We first show that \(N(d)\) is tight. By shortening the arcs slightly we can assume that they are disjoint and have diameter at least \(0.9d\). Cover \(\cl D\) by finitely many open balls of radius \(r=d/40\). For large \(n\) each such arc has a point in the ball around some centre \(z\), and a point at distance at least \(d/3\) from \(z\). So it crosses the annulus \(\{r<|x-z|_\infty<8r\}\). Suppose that \(m\ge2\) disjoint arcs cross it. They contain \(m\) disjoint crosscuts, which divide the annulus into \(m\) strips. The primal walk of a crosscut is on one of its sides. So at least \(m/2\) strips contain a primal walk that crosses \(\mathbb A=\{\frac32r<|x-z|_\infty<6r\}\). Two such walks in different strips belong to different clusters of \(D_n\cap\mathbb A\), because open edges do not meet the crosscuts. Hence \(m\le2X\) for this \(\mathbb A\), and Lemma~\ref{le:annulus} gives the claim.

Divide a loop into arcs by the successive first times at which the distance from the last division point is \(2^{-j}\). All arcs except the last one have diameter at least \(2^{-j}\), and the last has diameter at most \(2^{1-j}\). So the number of arcs is at most \(N(2^{-j})+1\). The set of loops in a bounded region for which this number is at most \(M_j\), for all \(j\), is relatively compact for the distance of closed curves, because each arc can be replaced by a segment between two points of a finite net. The number of loops of diameter at least \(2^{-j}\) is at most \(N(2^{-j})\). This gives the tightness and the other claims.
\end{proof}

By Lemma~\ref{le:point}, for a fixed \(z\in\partial D\) almost surely no loop of a subsequential limit passes through \(z\). Take a countable dense set of points \(z\). It follows that almost surely
\begin{equation}\label{eq:noarc}
\text{no loop of a subsequential limit contains an arc of }\partial D.
\end{equation}

\subsection{The wall and the flags}

Let \(W=W_n\) be the boundary of \(\{x:|x-y|_\infty\le\delta/3\text{ for some }y\in Q_n\}\), see Figure~\ref{fig:wall}. We call it the \emph{wall}. At each vertex of \(\lambda\) the cells of \(Q_n\) form one block of one, two or three cells, because \(\lambda\) is simple. The squares of half side \(\delta/3\) around different vertices are disjoint. So \(W\) is a simple closed polygon, obtained by moving each side of \(\lambda\) outwards by \(\delta/3\), and there are parametrizations of \(\lambda\) and \(W\) with distance at most \(\delta\). In particular \(d(W_n,\partial D)\to0\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.5,line cap=round]
\begin{scope}
\clip (-0.25,-0.62) rectangle (7.25,2.25);
\foreach \x/\y in {0/0,1/0,3/0,4/0,0/1,1/1,2/1,3/1,4/1,5/1,6/1}
  \fill[tilec!45] (\x,\y) rectangle ++(1,1);
\foreach \x/\y in {-1/0,-1/1,7/1} \fill[tilec!45] (\x,\y) rectangle ++(1,1);
\foreach \x in {0,1,2,3,4,5,6,7}{\draw[gray!55,thin] (\x,1)--(\x,2.3);}
\foreach \x in {0,1,2,3,4,5}{\draw[gray!55,thin] (\x,0)--(\x,1);}
\draw[gray!55,thin] (-.3,1)--(7.3,1) (-.3,2)--(7.3,2);
\draw[ink,very thick] (-.3,0)--(2,0)--(2,1)--(3,1)--(3,0)--(5,0)--(5,1)--(7.3,1);
\draw[dualc,thick] (-.3,-.333)--(2.333,-.333)--(2.333,.667)--(2.667,.667)--(2.667,-.333)--(5.333,-.333)--(5.333,.667)--(7.3,.667);
\foreach \a/\b/\c/\d in {.5/.5/.5/-.333,1.5/.5/1.5/-.333,1.5/.5/2.333/.5,2.5/1.5/2.5/.667,3.5/.5/2.667/.5,3.5/.5/3.5/-.333,4.5/.5/4.5/-.333,4.5/.5/5.333/.5,5.5/1.5/5.5/.667,6.5/1.5/6.5/.667}
  {\draw[dualc,densely dashed] (\a,\b)--(\c,\d); \fill[dualc] (\c,\d) circle (.04);}
\foreach \a/\b in {.5/.5,1.5/.5,3.5/.5,4.5/.5,.5/1.5,1.5/1.5,2.5/1.5,3.5/1.5,4.5/1.5,5.5/1.5,6.5/1.5}
  \fill[white,draw=dualc] (\a,\b) circle (.05);
\foreach \a/\b/\c/\d in {0/0/0/-.333,1/0/1/-.333,2/0/2/-.333,2/1/2.333/.667,3/1/2.667/.667,3/0/3/-.333,4/0/4/-.333,5/0/5/-.333,5/1/5.333/.667,6/1/6/.667,7/1/7/.667}
  \draw[black,thick] (\a,\b)--(\c,\d);
\foreach \a/\b in {0/0,1/0,2/0,2/1,3/1,3/0,4/0,5/0,5/1,6/1,7/1}
  \fill[ink] (\a,\b) circle (.05);
\draw[black!70,line width=1.1pt] (.75,-.25)--(1.25,-.25)--(1.25,.75)--(2.25,.75)--(2.25,1.25)--(.75,1.25)--cycle;
\foreach \a/\b in {1/-.25,2.25/.75} \fill[white,draw=black,thick] (\a,\b) circle (.055);
\end{scope}
\node[anchor=west,dualc] at (7.25,.667) {\(W\)};
\node[anchor=west,ink] at (7.25,1) {\(\lambda\)};
\end{tikzpicture}
\caption{The boundary loop \(\lambda\), the wall \(W\), the dual half-edges that end at the tips on \(W\) (dashed), and the spokes (short black segments). The grey loop surrounds an open cluster with three vertices, two of which are on \(\lambda\). It crosses the spokes of these vertices at two flags (circles).}\label{fig:wall}
\end{figure}

\paragraph{Dual graph.} Let \(D_n^*\) be the graph whose vertices are the centres of the cells of \(Q_n\) and one \emph{tip} on \(W\) for each edge \(e\) of \(\lambda\). The edges are the dual edges \(e^*\) of the edges \(e\) inside \(\lambda\) and, for each edge \(e\) of \(\lambda\), the part of \(e^*\) from the centre of the cell in \(Q_n\) to \(W\), which ends at the tip. The tips are distinct. If all tips are identified, this is the planar dual of \(D_n\). So by Euler's formula the dual-open edges form a critical random-cluster model on \(D_n^*\) with all tips identified.

\paragraph{Flags.} Let \(v\) be a vertex of \(\lambda\). If the cells of \(Q_n\) at \(v\) form one or two cells, there is an edge of \(\delta\Z^2\) at \(v\) outside \(Q_n\), and the \emph{spoke} of \(v\) is the part of one such edge between \(v\) and \(W\). If they form three cells, the spoke is the diagonal segment from \(v\) to \(W\) in the fourth cell. The spokes are disjoint, meet \(Q_n\) only at \(v\), and do not meet \(D_n^*\). Along \(W\) the ends of the spokes and the tips alternate. A spoke is covered by the tile of \(v\) up to distance \(\delta/4\) (up to the corner of the tile in the diagonal case), and beyond this point it does not meet the tiles of open edges. So it crosses exactly one loop of \(\Gamma_n\), at exactly one point, which we call the \emph{flag} of \(v\). From the flag one gets to infinity without meeting any tile of a cluster. Hence the flag of \(v\) is on the outer boundary of the cluster of \(v\), and
\begin{equation}\label{eq:flag}
\Gb_n\text{ consists of the loops of }\Gamma_n\text{ which contain a flag.}
\end{equation}
In the norm \(|\cdot|_\infty\) the loops stay within distance \(\delta/4\) of \(Q_n\). So they do not meet \(W\).

\paragraph{Colours.} We say that a path has the \emph{primal colour} if it is an open path in \(D_n\), and the \emph{dual colour} if it is a dual-open path in \(D^*_n\). The \emph{wall vertices} are the vertices of \(\lambda\) for the primal colour, and the tips for the dual colour.

\subsection{Charts and quads}

Let \(F_n\) be the conformal map of \(\Disk\) onto the interior of \(W_n\) with \(F_n(0)=o\) and \(F_n'(0)>0\). Here \(o\) and \(\varphi\colon\Disk\to D\) are as in Section~\ref{sec:cut}, and we normalize \(\varphi\) by \(\varphi'(0)>0\). By a theorem of Rad\'o \cite[Chapter~2]{Pom} \(F_n\to\varphi\) uniformly on the closed disk. Fix finitely many M\"obius maps \(m\) from \(\Disk\) onto \(\Hh\) such that the arcs \(m^{-1}((-1,1))\) cover the circle. For one of them put \(\chi_n=m\circ F_n^{-1}\). For a point \(z\) inside or on \(W_n\) with \(\chi_n(z)=x+iy\) we call \(x\) the \emph{position} and \(y\) the \emph{height} of \(z\). In what follows we describe subsets of the closed interior of \(W_n\) by their images under \(\chi_n\), and distances are measured there unless stated otherwise. The wall is at height \(0\). All windows and scales will be fixed before \(n\to\infty\).

Since \(\varphi\) is injective on the closed disk, for points in a bounded part of the chart the distance in the plane tends to \(0\) if and only if the distance in the chart does, uniformly. Hence a lattice step has length \(o(1)\) in the chart. The arc of \(\lambda\) between two of its vertices, in a bounded part of the chart, follows the interval between their positions up to an error \(o(1)\).

\begin{lemma}\label{le:quads}
\begin{enumerate}[label=(\alph*)]
\item Let \(a<b\) and \(0<y_1<y'<y_2\). There are discrete quads \(T_n\) whose boundary loops converge in the chart to the boundary of \([a,b]\times[y_1,y_2]\), side by side, and lattice paths in \(T_n\) which converge to \([a,b]\times\{y'\}\) and divide \(T_n\) into two discrete quads. This holds for the lattice \(\delta\Z^2\) and for the dual lattice.
\item Let \(\zeta\in\R\) and \(s>0\). There are discrete quads \(P_n\subset D_n\) with successive sides \(\sigma_-,\tau',\sigma_+,\tau\) such that \(\sigma_-\) and \(\sigma_+\) are arcs of \(\lambda\) which converge in the chart to \([\zeta-2s,\zeta-s]\) and \([\zeta+s,\zeta+2s]\), and \(\tau,\tau'\) converge to the half-circles of radius \(s\) and \(2s\) around \(\zeta\). For large \(n\) the extremal distance between \(\sigma_-\) and \(\sigma_+\) in \(P_n\) is at most \(11\).
\end{enumerate}
\end{lemma}

\begin{proof}
For a curve \(S\) in the closed interior of \(W_n\) there is a lattice path within distance \(2\delta\) of \(S\) which follows \(S\) in order. If \(S\) is simple with a fixed image in the chart, we can erase loops from the path and it still follows \(S\) up to \(o(1)\) in the chart.

(a) Apply this to the five segments, extended by a small amount at both ends. The two vertical paths are disjoint, and so are the three horizontal ones. Each horizontal path crosses both vertical paths, near the corners, and contains a subpath which joins the two vertical paths and has no other point on them. The subpaths of the vertical paths between the ends of these subpaths complete the simple loops.

(b) The end of the half-circle at \(\zeta-s\) lies on \(W_n\), so there is a vertex of \(\lambda\) at distance at most \(\delta\) from it in the plane. So there is a lattice path that follows the half-circle and joins two vertices of \(\lambda\) near \(\zeta-s\) and \(\zeta+s\). Points of height bounded below are inside \(\lambda\). Cut the path at its last vertex on \(\lambda\) before its highest part and at its first vertex on \(\lambda\) after it, and erase loops. The result is a path inside \(\lambda\) between two vertices of \(\lambda\), which have height \(o(1)\) and are therefore close to \(\zeta\pm s\). For radius \(2s\) do the same. The two paths and two arcs of \(\lambda\) form a simple lattice loop. It encloses only edges of \(D_n\).

For large \(n\), a curve in \(P_n\) from \(\tau\) to \(\tau'\) has length at least \(0.8s\) in the chart, and the area of \(P_n\) in the chart is at most \(\frac\pi2(2.1s)^2\). The chart is conformal. So the extremal distance between \(\tau\) and \(\tau'\) is at least \((0.8)^2/(\frac\pi2(2.1)^2)>\frac1{11}\).
\end{proof}

The bound \(11\) does not depend on \(s\), \(\zeta\) or \(D\). Here it is essential that Theorem~\ref{th:rsw} allows arbitrary discrete quads and free boundary conditions. Fjords and slits in \(\sigma_\pm\) do no harm.

\paragraph{Dual quads.} Let \(P=P_n\) be as in (b), and \(P^*\) the graph with the centres of the cells of \(P\) as vertices, the dual edges of the edges inside the boundary loop of \(P\), and for each edge of this loop a separate edge that ends at a separate \emph{leaf}. The free measure \(\free{P^*}\) is the law of the dual-open edges for \(\phi^1_P\). If there is no open path in \(P\) from \(\tau\) to \(\tau'\), then a path of dual-open edges in \(P^*\) joins a leaf at \(\sigma_-\) to a leaf at \(\sigma_+\). Indeed, consider the dual edges of the edges of \(P\) which join a vertex connected to \(\tau\) with a vertex not connected to \(\tau\). They are dual-open, an even number of them meets at each cell centre, an odd number crosses \(\sigma_-\), an odd number crosses \(\sigma_+\), and none crosses \(\tau\) or \(\tau'\). A cluster formed by these dual edges has an even number of leaves in total, so one of the clusters has leaves at both \(\sigma_-\) and \(\sigma_+\). So by Theorem~\ref{th:rsw} and Lemma~\ref{le:quads}(b) there is \(c_1>0\), which depends only on \(q\), such that for large \(n\)
\begin{equation}\label{eq:half}
\free P(\sigma_-\leftrightarrow\sigma_+)\ge c_1,\qquad \free{P^*}(\sigma_-\leftrightarrow\sigma_+)\ge c_1 .
\end{equation}

\subsection{Leftmost paths}\label{sec:left}

Fix one of the charts, \(-2\le a<b\le2\) and \(0<H\le\frac1{10}\). We look at paths which descend from height \(2H\). There are two versions, with the same notation.

\emph{Version A,} for either colour. Let \(0<h<H/4\). Take \(T\) as in Lemma~\ref{le:quads}(a) for \([a,b]\times[h,2H]\) and \(y'=H\), in the lattice of the colour. Let \(T^+\) be the upper part, for \([a,b]\times[H,2H]\), and let \(B\) be the bottom side of \(T\).

\emph{Version B,} for the dual colour only. Take \(T^+\) as in Lemma~\ref{le:quads}(a) for \([a,b]\times[H,2H]\). Join its lower corners to \(W\) by two curves outside \(T^+\) which stay within distance \(o(1)\) of the vertical segments \(\{a\}\times[0,H]\) and \(\{b\}\times[0,H]\). Let \(T\) be the region between the top side of \(T^+\) and \(W\), bounded by these curves and the lateral sides of \(T^+\), and let \(B\) be the set of tips in \(T\).

A \emph{crossing cluster} is a cluster of the colour in \(T^+\) which joins the top and the bottom side of \(T^+\). Given all edges outside \(T^+\), the number of crossing clusters is at least \(k\) with probability at most \((1-\eta)^k\), where \(\eta>0\) depends on \(H\) and \(b-a\) only. This follows as in Lemma~\ref{le:annulus}, from Theorem~\ref{th:rsw} for the wired measure on \(T^+\). The extremal distance between the top and the bottom side is at least \(H/(2(b-a))\) for large \(n\). In particular
\begin{equation}\label{eq:labels}
\E[\text{number of crossing clusters}]\le C(H,b-a).
\end{equation}

A path is \emph{in} \(T\) if all its edges are contained in \(T\). A path is \emph{admissible} for a crossing cluster \(\ell\) if it is a path of the colour in \(T\) without repeated vertices, starts at a vertex of \(\ell\) on the top side, ends on \(B\), has no other vertices on the top side or on \(B\), and uses no edge of \(B\). An admissible path \(\pi\) from \(v\) to \(x\) is extended as follows. Consider \(T\) as a subset of the chart. The conformal map from the exterior of \(T\) in the plane onto the exterior of the rectangle, normalized at infinity, tends to the identity uniformly up to the boundary as \(n\to\infty\), again by Rad\'o's theorem. The preimages of the rays from the centre of the rectangle are disjoint curves. Let \(\alpha_v\) be the one that starts at \(v\), up to height \(3H\). In version~A let \(\beta_x\) be the one that starts at \(x\in B\), up to its first point on the wall. For large \(n\) it stays within distance \(c_2h\) of \(x\), where \(c_2\ge1\) depends on \(H\) and \(b-a\) only. In version~B the boundary of \(T\) converges to that of \([a,b]\times[0,2H]\), the curves \(\alpha_v\) are defined in the same way, and there are no curves \(\beta_x\). The curve \(\Pi=\alpha_v\cup\pi\cup\beta_x\) is simple and joins height \(3H\) to the wall in the region \(\{|{\rm position}|<8,\ 0\le{\rm height}\le3H\}\), which it divides into a left and a right part.

If \(\pi_1\) and \(\pi_2\) are admissible for \(\ell\), the boundary of the leftmost component of the complement of \(\Pi_1\cup\Pi_2\) belongs to an admissible path for \(\ell\), composed of parts of \(\pi_1\) and \(\pi_2\). Indeed \(\pi_1\) and \(\pi_2\) have no other vertices on the top side or on \(B\), so this boundary contains only one of the curves \(\alpha_v\) and one of the curves \(\beta_x\), or one endpoint on \(B\) in version~B. Hence, if \(\ell\) has an admissible path, there is a leftmost one, which we denote by \(p_\ell\). For a given path \(\pi\) one has \(p_\ell=\pi\) if and only if \(\pi\) is admissible for \(\ell\) and no other admissible path for \(\ell\) is contained in the closure of the left part. So this event depends only on the edges of \(T^+\), the edges of \(\pi\), and the edges of \(T\) to the left of \(\pi\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=.74,line cap=round]
\begin{scope}
\fill[tilec!60] (-1.6,0) arc (180:0:1.6) -- (.8,0) arc (0:180:.8) -- cycle;
\draw[dualc,thick] (-3.0,0)--(3.0,0); \node at (0,-.32) {\small wall};
\draw[gray] (-2.6,.28)--(2.6,.28); \node at (2.2,.6) {\small \(B\)};
\draw[gray] (-2.6,2.3)--(2.6,2.3);
\draw[gray] (-2.6,3.4)--(2.6,3.4);
\draw[gray] (-2.6,.28)--(-2.6,3.4) (2.6,.28)--(2.6,3.4);
\node at (-2.05,2.85) {\small \(T^+\)};
\node[left] at (-2.6,3.4) {\small \(2H\)}; \node[left] at (-2.6,2.3) {\small \(H\)}; \node[left] at (-2.6,.3) {\small \(h\)};
\draw[gray] (-1.6,0) arc (180:0:1.6) (-.8,0) arc (180:0:.8);
\draw[ink,very thick] plot[smooth,tension=.7] coordinates {(.5,3.4)(.1,2.9)(.45,2.4)(-.1,1.9)(.2,1.4)(-.25,.9)(0,.28)};
\draw[ink,densely dotted,thick] (.5,3.4)--(.62,4.0);
\draw[ink,densely dotted,thick] (0,.28)--(-.03,0);
\node[ink,right] at (.35,2.72) {\small \(p_\ell\)};
\fill[ink] (0,.28) circle (.05) node[left] {\small \(x\)};
\draw[black,very thick] plot[smooth,tension=.7] coordinates {(1.2,0)(1.3,.4)(1.0,.8)(.75,1.15)(.4,1.2)(.13,1.3)};
\fill (1.2,0) circle (.05);
\node at (-1.2,-.27) {\small \(\sigma_-\)}; \node at (1.2,-.27) {\small \(\sigma_+\)};
\end{scope}
\begin{scope}[xshift=5.75cm]
\fill[tilec!60] (-1.6,0) arc (180:0:1.6) -- (.8,0) arc (0:180:.8) -- cycle;
\draw[gray] (-1.6,0) arc (180:0:1.6) (-.8,0) arc (180:0:.8);
\draw[dualc,thick] (-3.0,0)--(3.0,0);
\draw[gray] (-2.6,2.3)--(2.6,2.3) (-2.6,3.4)--(2.6,3.4) (-2.6,2.3)--(-2.6,3.4) (2.6,2.3)--(2.6,3.4);
\draw[gray,densely dashed] plot[smooth,tension=.7] coordinates {(-2.6,2.3)(-2.5,1.6)(-2.68,.8)(-2.6,0)};
\draw[gray,densely dashed] plot[smooth,tension=.7] coordinates {(2.6,2.3)(2.7,1.5)(2.52,.7)(2.6,0)};
\node at (-2.0,2.85) {\small \(T^+\)}; \node at (-2.1,1.75) {\small \(T\)};
\draw[ink,very thick] plot[smooth,tension=.7] coordinates {(.5,3.4)(.1,2.9)(.45,2.4)(-.1,1.9)(.2,1.4)(-.25,.9)(0,0)};
\draw[ink,densely dotted,thick] (.5,3.4)--(.62,4.0);
\node[ink,right] at (.35,2.72) {\small \(p_\ell\)};
\fill[ink] (0,0) circle (.06) node[below,black] {\small \(x\)};
\draw[black,very thick] plot[smooth,tension=.7] coordinates {(1.2,0)(1.3,.4)(1.0,.8)(.75,1.15)(.4,1.2)(.13,1.3)};
\fill (1.2,0) circle (.06);
\end{scope}
\begin{scope}[xshift=11.6cm]
\draw[dualc,thick] (-2.4,0)--(2.4,0);
\fill[tilec!60] plot[smooth,tension=.6] coordinates {(-1.5,3.4)(-1.7,2.4)(-1.0,1.6)(-.9,.8)(-.1,.22)(.7,.7)(.75,1.5)(1.5,2.3)(1.3,3.4)} -- cycle;
\draw[gray,dashed] (-2.4,3.4)--(2.4,3.4) node[right,black] {\small \(4H\)};
\draw[gray] (-2.2,1.7)--(2.2,1.7) node[right,black] {\small \(2H\)};
\draw[black!75,very thick] plot[smooth,tension=.6] coordinates {(-1.5,3.4)(-1.7,2.4)(-1.0,1.6)(-.9,.8)(-.1,.22)(.7,.7)(.75,1.5)(1.5,2.3)(1.3,3.4)};
\draw[ink,very thick] plot[smooth,tension=.7] coordinates {(-1.2,2.75)(-1.25,2.2)(-.6,1.6)(-.55,.95)(-.05,.5)};
\fill[ink] (-.05,.5) circle (.05);
\node at (.25,2.55) {\small pocket};
\node[black!75] at (1.95,2.75) {\small loop};
\end{scope}
\end{tikzpicture}
\caption{Left: the leftmost path \(p_\ell\) of a crossing cluster in version~A, with its extensions (dotted), and a connection from the wall to \(p_\ell\) in a half-annulus. Middle: version~B, where \(p_\ell\) ends at a tip \(x\) on the wall. The dashed curves are the lower parts of the sides of \(T\). Right: a loop that comes close to the wall and leaves again without a flag. The walk on the inner side is trapped in a pocket. By Proposition~\ref{pr:attach} it would be connected to the wall.}\label{fig:attach}
\end{figure}

\begin{lemma}\label{le:scale}
Let \(s\le H/8\), and in version~A also \(s\ge32c_2h\). For a crossing cluster \(\ell\) with an admissible path let \(x\) be the endpoint of \(p_\ell\), and let \(\cS_s(\ell)\) be the event that a path of the colour joins a wall vertex whose position exceeds that of \(x\) by at least \(0.7s\) to \(p_\ell\), and is contained in \(\{w:0.7s<|w-x|<2.3s\}\). Condition on the configuration in \(T^+\), on \(p_\ell\), on the edges of \(T\) to the left of \(p_\ell\), and on all edges which are not contained in \(\{w:0.7s<|w-x|<2.3s\}\). If \(n\) is large, depending on \(s,h,H,a,b\), the conditional probability of \(\cS_s(\ell)\) is at least \(c_1\).
\end{lemma}

\begin{proof}
Let \(\pi=p_\ell\), and let \(\zeta\) be a point of the grid \(\frac s{10}\Z\) next to the position of \(x\). Take \(P\) as in Lemma~\ref{le:quads}(b) for \(\zeta\) and \(s\). There are finitely many choices of \(\zeta\), so we can assume that \(P\subset\{w:0.75s<|w-x|<2.25s\}\) for all of them, and similarly \(P^*\). All this is below height \(H/2\), and so below \(T^+\).

\emph{Primal colour.} We claim that every path in \(P\) from \(\sigma_-\) to \(\sigma_+\) has a vertex on \(\pi\). The curve \(\beta_x\) is within distance \(c_2h\le s/32\) of \(x\), so it does not meet \(P\). Add to the path the spokes of its endpoints. We get a curve that joins two points of the wall to the left and to the right of the endpoint of \(\Pi\), so it meets \(\Pi\). The spokes meet \(\pi\) at most at their endpoints on \(\lambda\), and are disjoint from \(\alpha_v\cup\beta_x\). So the path meets \(\pi\), and it does so at a vertex.

Let \(F\) be the set of vertices of \(P\) which are joined to \(\sigma_+\) by a path in \(P\), open or not, without vertices on \(\pi\). Let \(E\) be the set of edges of \(P\) with an endpoint in \(F\). The other endpoint is in \(F\) or on \(\pi\). All edges in \(E\) are to the right of \(\Pi\), since those starting from \(\sigma_+\) are and \(\Pi\) is not crossed. They are below \(T^+\) and in \(P\). So they are not among the edges on which we condition. An edge of \(P\) outside \(E\) can meet the edges in \(E\) only on \(\pi\). In the conditional law of the edges of \(E\), given all other edges, all vertices of \(\pi\) are identified, because \(\pi\) is open. By Lemma~\ref{le:dom}, with \(S\) the set of vertices of \(\pi\) in \(P\), the conditional probability that there is an open path in \(E\) from \(\sigma_+\) to \(\pi\) is at least its probability under \(\free P\). If \(\sigma_-\leftrightarrow\sigma_+\) in \(P\), follow the open path from \(\sigma_+\) up to its first vertex on \(\pi\). So this probability is at least \(c_1\) by \eqref{eq:half}. If \(\sigma_+\) has a vertex on \(\pi\) there is nothing to prove.

\emph{Dual colour.} Use \(P^*\) in the same way. Each edge of \(P^*\) corresponds to an edge of \(D^*_n\). A leaf at an edge of \(\sigma_\pm\) corresponds to a tip. A leaf at an edge of \(\tau\) or \(\tau'\) corresponds to the centre of the neighbouring cell, so different vertices of \(P^*\) can correspond to one vertex of \(D_n^*\). Paths between \(\sigma_-\) and \(\sigma_+\) do not use the latter leaves. Let \(F\) be the set of vertices of \(P^*\) that are joined to the leaves at \(\sigma_+\) by a path in \(P^*\) which has no vertex corresponding to a vertex of \(\pi\). As before, every path in \(P^*\) from \(\sigma_-\) to \(\sigma_+\) meets \(\pi\). In version~B the endpoint \(x\) of \(\pi\) is itself on the wall. The identifications in \(D^*_n\) of vertices that are different in \(P^*\), and those of the tips, only add to the boundary conditions. So Lemma~\ref{le:dom} applies to the graph \(P^*\).
\end{proof}

\begin{proposition}\label{pr:attach}
Let \(a,b,H\) be fixed.
\begin{enumerate}[label=(\alph*)]
\item In version~A, the probability that there is a crossing cluster \(\ell\) with an admissible path for which \(p_\ell\) is not joined to a wall vertex by a path of the colour below height \(H/2\) tends to \(0\) if first \(n\to\infty\) and then \(h\to0\).
\item In version~B let \(0<\rho<H/64\). The probability that there is a crossing cluster \(\ell\) with an admissible path for which none of the events \(\cS_s(\ell)\) with \(s\in\{8^j:j\in\Z\}\cap[8\rho,H/8]\) occurs tends to \(0\) if first \(n\to\infty\) and then \(\rho\to0\).
\end{enumerate}
\end{proposition}

\begin{proof}
In (a) use the scales \(s=8^j\) in \([32c_2h,H/8]\). The regions \(\{0.7s<|w-x|<2.3s\}\) are disjoint for different scales. By Lemma~\ref{le:scale}, given the configuration in \(T^+\), a crossing cluster \(\ell\) and \(p_\ell\), all events \(\cS_s(\ell)\) fail with probability at most \((1-c_1)^k\), where \(k\) is the number of scales. By \eqref{eq:labels} the probabilities in question are at most \(C(H,b-a)(1-c_1)^k\) for large \(n\), and \(k\to\infty\) as \(h\to0\) or \(\rho\to0\).
\end{proof}

\subsection{Contacts with the boundary}

Consider a subsequence along which \(\Gamma_n\) converges in distribution, and realize it by Skorokhod's theorem as almost sure convergence. Let \(a_1,a_2,\dots\) be the loops of the limit. We parametrize them by the circle, without intervals on which they are constant. There are loops \(A_{n,i}\) of \(\Gamma_n\), distinct for different \(i\), with parametrizations which converge uniformly to \(a_i\). Let \(\mathcal T_{n,i}\) be the finite set of times at which \(A_{n,i}\) is at a flag, and \(\mathcal T_i=\{t:a_i(t)\in\partial D\}\).

\begin{proposition}\label{pr:contact}
For every \(i\), \(\mathcal T_{n,i}\to\mathcal T_i\) in probability in the Hausdorff metric, where the empty set is an isolated point. So along a further subsequence, which does not depend on the realization, this convergence holds almost surely for all \(i\). Then \(A_{n,i}\in\Gb_n\) for all large \(n\) if \(a_i\) meets \(\partial D\), and \(A_{n,i}\notin\Gb_n\) for all large \(n\) otherwise.
\end{proposition}

\begin{proof}
The flags have distance at most \(\delta\) from \(\lambda_n\). So limits of flag times are in \(\mathcal T_i\). By compactness the largest distance of a point of \(\mathcal T_{n,i}\) from \(\mathcal T_i\) tends to \(0\), and \(\mathcal T_{n,i}=\emptyset\) for large \(n\) if \(\mathcal T_i=\emptyset\). It remains to show that points of \(\mathcal T_i\) are close to flag times. Fix a chart. For \(\rho\in(0,1)\) and \(h>0\) let \(\mathcal N_n(\rho,h)\) be the event that there is a loop of \(\Gamma_n\) and an arc \(\gamma\) of it, without flags, with the following property. It contains a point \(w\) with position in \([-1,1]\) and height less than \(h/2\), and in both directions from \(w\) it contains a point at distance at least \(\rho\) from \(w\). We show that
\begin{equation}\label{eq:near}
\lim_{h\to0}\limsup_{n\to\infty}\Prob(\mathcal N_n(\rho,h))=0 .
\end{equation}

Let \(g_j=j\rho/8\), and let the position of \(w\) be in \([g_j,g_{j+1}]\). Let \(H<\rho/64\) and \(h<H/4\). The rectangle \([g_{j-2},g_{j+3}]\times[0,4H]\) is contained in the disk of radius \(\rho\) around \(w\). So in both directions from \(w\) there is a first point of \(\gamma\) which has height \(4H\) or position \(g_{j-2}\) or \(g_{j+3}\). If one of these two points does not have height \(4H\), then a loop whose diameter in the chart is at least \(\rho/4\) comes within distance \(4H\) of one of the finitely many wall points at the positions \(g_k\). In the plane these points depend on \(n\), but they converge to fixed points of \(\partial D\). By Lemma~\ref{le:point} and the properties of the chart the probability of this has a \(\limsup\) in \(n\) which tends to \(0\) as \(H\to0\).

In the other case let \(\gamma'\) be the part of \(\gamma\) between these two points. Together with the segment between its endpoints at height \(4H\) it forms a Jordan curve. Let \(\Upsilon\) be its interior, the \emph{pocket}, see Figure~\ref{fig:attach}. It does not meet \(W\). Take a corner of tiles on \(\gamma'\) next to \(w\), and the segment \([v,v^*]\) through it. One of \(v\) and \(v^*\) is in \(\Upsilon\). Follow the primal or dual walk of \(\gamma'\) from this vertex in one direction, until its height exceeds \(3H\). It does not leave \(\Upsilon\), because its edges do not meet \(\gamma'\) and it stays below height \(4H\). All cell centres inside \(W\) belong to \(Q_n\). So this walk contains a path of one of the colours. It leads from height less than \(h\) to height \(3H\), at positions in \([g_{j-2}-o(1),g_{j+3}+o(1)]\).

Use version~A for this colour with \(a=g_{j-3}\), \(b=g_{j+4}\). The path contains a subpath between \(B\) and the top side of \(T\) without other vertices on them, and this subpath is admissible for some crossing cluster \(\ell\). Suppose that the event in Proposition~\ref{pr:attach}(a) does not occur. Then the walk is connected to \(p_\ell\) by \(\ell\), and \(p_\ell\) to a wall vertex \(y\), by paths of the colour below height \(3H\). These paths do not meet \(\gamma'\), so \(y\in\Upsilon\). For the dual colour this is impossible, since \(y\in W\). For the primal colour \(y\) is a vertex of \(\lambda\). Its spoke ends on \(W\), outside \(\Upsilon\), and has height \(o(1)\). So it crosses \(\gamma'\), at the flag of \(y\). But \(\gamma\) has no flags. Hence in this case the event in Proposition~\ref{pr:attach}(a) occurs, for one of finitely many windows and one of the two colours. Let \(n\to\infty\), then \(h\to0\), then \(H\to0\). This proves \eqref{eq:near}.

Now fix \(i\) and \(\epsilon>0\). Consider the event that some \(t\in\mathcal T_i\) has distance more than \(\epsilon\) from \(\mathcal T_{n,i}\). Choose \(\eta>0\) such that the arcs \(m^{-1}([-1+\eta,1-\eta])\) still cover the circle. In the limiting chart \(\chi=m\circ\varphi^{-1}\) for one of the maps \(m\), the position of \(\chi(a_i(t))\) is in \([-1+\eta,1-\eta]\). Within time \(\epsilon\) after \(t\), and also before \(t\), the curve \(\chi\circ a_i\) reaches a positive distance from \(\chi(a_i(t))\), because \(a_i\) is not constant on any interval. The smallest such distance, for all \(t\in\mathcal T_i\), both directions and all such charts, is positive by continuity and compactness. So for \(\rho>0\) it is larger than \(2\rho\), up to an event whose probability tends to \(0\) as \(\rho\to0\). Outside this event, and if \(A_{n,i}\) is sufficiently close to \(a_i\), depending on \(\rho\) and \(h\), the event \(\mathcal N_n(\rho,h)\) occurs for one of the charts. Let \(n\to\infty\), then \(h\to0\), then \(\rho\to0\). By \eqref{eq:near} the probability of the event that we consider tends to \(0\) as \(n\to\infty\). This proves the convergence in probability. The last claim follows from \eqref{eq:flag}.
\end{proof}

From now on we use a subsequence as in Proposition~\ref{pr:contact}.

\begin{proposition}\label{pr:once}
Almost surely every point of \(\partial D\) is visited at most once by the loops \(a_1,a_2,\dots\), all loops and all times counted together.
\end{proposition}

\begin{proof}
Fix a chart and \(H\in(0,\frac1{10})\). For \(\rho>0\) let \(\mathcal M_n(H,\rho)\) be the event that there are two disjoint arcs of loops of \(\Gamma_n\), of the same or of different loops, with positions in \([-\frac32,\frac32]\), such that each contains a flag from which it reaches height \(4H\) in both directions, and such that the positions of the ends of the two spokes on \(W\) differ by at most \(\rho\). We show that
\begin{equation}\label{eq:two}
\lim_{\rho\to0}\limsup_{n\to\infty}\Prob(\mathcal M_n(H,\rho))=0 .
\end{equation}

Let \(v\) and \(v'\) be the vertices of the two flags. They are different, since a spoke crosses the loops only once. Let \(l<r\) be the positions of the ends of their spokes on \(W\), where \(v\) belongs to \(l\). Let \(\gamma\) be the arc that starts at the flag of \(v\), with the primal side on its left and the dual side on its right, up to its first point at height \(4H\). Let \(\gamma'\) be an arc from the flag of \(v'\) up to height \(4H\). Extend both to \(W\) along the outer parts of the spokes. We get two disjoint crosscuts \(\bar\gamma\) and \(\bar\gamma'\) of the region below height \(4H\), with ends on the wall at \(l\) and \(r\). The dual side of \(\gamma\) is on the right of \(\bar\gamma\), directed away from the wall.

Follow the dual walk of \(\gamma\) backwards, from the first time at which \(\gamma\) has height \(3H\) towards the flag. It starts at the centre of a cell of \(Q_n\). Near the flag the dual vertices next to \(\gamma\) are centres of cells outside \(Q_n\). So there is a first step which leaves \(Q_n\). This step crosses an edge of \(\lambda\), and we stop at its tip. The result is a dual-open path from height \(3H-o(1)\) to a tip, below height \(3H+o(1)\). It does not cross the loops or the spokes, and it starts between \(\bar\gamma\) and \(\bar\gamma'\). So the position of its tip is in \((l,r)\).

Use version~B with \(a=-2\), \(b=2\). The dual path contains an admissible path of a crossing cluster \(\ell\), so \(p_\ell\) exists. It is connected to the dual path by dual-open paths below height \(2H+o(1)\). The primal walks of \(\gamma\) and \(\gamma'\) contain open paths from \(v\) and \(v'\) to height \(3H-o(1)\). With the spokes of \(v\) and \(v'\) they separate the region below height \(\frac52H\), and dual-open paths do not cross them. So the endpoint \(x\) of \(p_\ell\) is also between \(l\) and \(r\).

Suppose that \(\cS_s(\ell)\) occurs for some \(s\ge8\rho\). Then \(x\) is connected by dual-open paths below height \(2H+o(1)\) to a tip at position at least \(x+0.7s>x+\rho\ge r\). The open path from \(v'\) to height \(3H-o(1)\), with the spoke of \(v'\), would have to cross them, which is impossible. So none of these events occurs, and Proposition~\ref{pr:attach}(b) gives \eqref{eq:two}.

Now suppose that a point of \(\partial D\) is visited at two different times, or by two different loops. Choose disjoint time intervals around the two visits, so short that the loops stay at positions in \((-\frac32,\frac32)\) of one of the charts. By \eqref{eq:noarc}, and since the loops are not constant on intervals, on each side of both visits the loops reach a positive height within these intervals. Let \(H\) be rational and so small that this height is more than \(4H\). By Proposition~\ref{pr:contact} the two visits are limits of flag times. So \(\mathcal M_n(H,\rho)\) occurs for every \(\rho>0\) and all \(n\ge n_0(\rho)\). By \eqref{eq:two} this has probability \(0\).
\end{proof}

\section{Matching the loops}\label{sec:match}

\subsection{A fixed collar}

We return to the setting of Section~\ref{sec:cut}. Fix a collar, and assume almost sure convergence of the plane loops. On \(\cG\) let \(f\colon D\to U_o(L)\) be as there. The loops with a point in \(U_o(L)\) are \(f\circ b\), where \(b\) runs through a nested \(\CLE_\kappa\) \(\Gamma\) in \(D\). For large \(n\) let \(G_n\) be the interior of \(L_n\), and \(g_n\colon G_n\to D\) the conformal map with \(g_n(o)=o\), \(g_n'(o)>0\). We parametrize all loops of \(\Gamma\) without intervals of constancy. By Lemma~\ref{le:cle} the times at which a loop of \(\Gamma\) is in \(D\) are dense.

\begin{lemma}\label{le:small}
There is \(C\) such that the following holds for \(0<r<\frac1C\). Let \(G\) be a simply connected domain, \(z\in G\), and \(g\colon G\to\Disk\) conformal with \(g(z)=0\). If \(E\subset G\) is connected, \(\diam E\le r\) and \(\dist(z,E)>2\sqrt r\), then \(\diam g(E)\le C(\log\frac1r)^{-1/2}\).
\end{lemma}

\begin{proof}
Let \(x\in E\). For \(r<\varrho<\sqrt r\) let \(\Lambda(\varrho)\) be the total length of \(g(\{|w-x|=\varrho\}\cap G)\). By the Cauchy--Schwarz inequality \(\Lambda(\varrho)^2\le2\pi\varrho\int|g'|^2\), with the integral over this part of the circle. So \(\int_r^{\sqrt r}\Lambda(\varrho)^2\frac{d\varrho}\varrho\le2\pi\cdot\pi\), and for some \(\varrho\) we have \(\Lambda(\varrho)\le\epsilon:=2\pi(\log\frac1r)^{-1/2}\). Assume \(\epsilon<\frac12\). If the whole circle is in \(G\), its image is a closed curve of length at most \(\epsilon\) around \(g(E)\), and the claim holds. Otherwise the ends of each component of the image are on the unit circle, so the image lies in \(\{|w|>1-\epsilon\}\). Every radius from \(0\) to a point of \(g(E)\) meets the image, because its preimage joins \(z\) to \(E\). So \(g(E)\) lies in \(\{|w|>1-\epsilon\}\), and the set of its arguments is an interval of length at most \(2\epsilon\).
\end{proof}

\begin{lemma}\label{le:collar}
Let \(b\) be a loop of \(\Gamma\), and let \(\beta_n\) be loops of the plane model with \(\beta_n\to f\circ b\) uniformly. Then for large \(n\) the loop \(\beta_n\) is in \(G_n\), and \(g_n\circ\beta_n\to b\) uniformly. If \(b\) meets \(\partial D\), then for large \(n\) no loop strictly inside \(L_n\) surrounds \(\beta_n\). So \(\beta_n\) is the outer boundary of an open cluster of the configuration on \(A_n\).
\end{lemma}

\begin{proof}
A compact path in \(U_o(L)\) from \(o\) is contained in \(G_n\) for large \(n\). So \(U_o(L)\) is contained in the kernel of every subsequence of \((G_n)\). A point of \(L\) is a limit of points of \(L_n\) and is not in the kernel. So \(G_n\) converges to \(U_o(L)\) in the sense of Carath\'eodory, and \(g_n\to f^{-1}\) uniformly on compact subsets of \(U_o(L)\). The loop \(f\circ b\) has a point in \(U_o(L)\), and \(\beta_n\) and \(L_n\) are disjoint, so \(\beta_n\subset G_n\) for large \(n\). At the times at which \(b\) is in \(D\), a dense set, \(g_n\circ\beta_n\to b\). The curves \(\beta_n\) are equicontinuous and stay away from \(o\). By Lemma~\ref{le:small}, applied to \(\varphi^{-1}\circ g_n\), the curves \(g_n\circ\beta_n\) are equicontinuous too. This gives the first claim.

It follows that \(f\circ b\) has the same winding number around \(f(z)\) as \(b\) around \(z\), for \(z\in D\setminus b\). Let \(b\) meet \(\partial D\), and suppose that for infinitely many \(n\) a loop \(\beta_n'\) strictly inside \(L_n\) surrounds \(\beta_n\). By \ref{C:chain} \(b\) surrounds a point of \(D\). So there is a point \(w\in U_o(L)\) from the dense set in \ref{C:chain} which is surrounded by \(f\circ b\) and, for large \(n\), by \(\beta_n\) and \(\beta_n'\). The diameters of the \(\beta'_n\) are bounded below. So along a subsequence they converge to a loop \(\beta'\ne f\circ b\) of the whole-plane \(\CLE_\kappa\), which surrounds \(w\). As we saw in Section~\ref{sec:cut}, the order of the loops around \(w\) is preserved. So \(\beta'\) surrounds \(f\circ b\), and \(L\) surrounds \(\beta'\). By \ref{C:chain} \(U_w(\beta')\subsetneq U_w(L)=U_o(L)\). So \(\beta'\) has a point in \(U_o(L)\), and \(\beta'=f\circ b'\) for a loop \(b'\ne b\) of \(\Gamma\). By the equality of winding numbers \(b'\) surrounds \(b\). This contradicts Lemma~\ref{le:cle}.

The loops strictly inside \(L_n\) are the loops of the configuration on \(A_n\). An inner boundary of a cluster is surrounded by its outer boundary. So \(\beta_n\) is an outer boundary.
\end{proof}

In particular every finite list of loops of \(\Gamma\) is a uniform limit of disjoint simple loops in \(D\). We orient a loop \(b\) of \(\Gamma\) that meets \(\partial D\) such that its winding number around the points which it surrounds is \(1\). Then the simple loops \(g_n\circ\beta_n\) which converge to \(b\) are positively oriented for large \(n\). Each discrete loop will be oriented with the adjacent open cluster on its left. This is the positive orientation for outer boundaries.

\subsection{The coupling}\label{sec:couple}

Take any subsequence of the meshes. All \(n\) and \(n_k\) below belong to it. We show that along a further subsequence \((\Gamma_n\setminus\Gb_n,\Gb_n)\) has the limit claimed in Theorem~\ref{th:main}. By Lemma~\ref{le:tight} we can assume that \(\Gamma_n\) converges in distribution.

Let \(\varepsilon_k=1/k\). Choose \(\sigma_k\to0\) and then \(n_k\) as follows. For the inner collar with \(\sigma=\sigma_k\), couple the plane model at mesh \(\delta_{n_k}\) and the whole-plane \(\CLE_\kappa\) as in Section~\ref{sec:cut}, and condition on \(\cG\). Let \(L^{(k)}\), \(f_k\) and \(\Gamma^{(k)}\) be the objects \(L\), \(f\) and \(\Gamma\) for this collar. Then \(\Gamma^{(k)}\) has the law of a nested \(\CLE_\kappa\) in \(D\). Given the plane model, draw \(\omega_{n_k}\) from the coupling in Proposition~\ref{pr:agree}, conditionally independent of \(\Gamma^{(k)}\). The probability of \(\cG_n\,\triangle\,\cG\) tends to \(0\) as \(n\to\infty\). So we can choose \(\sigma_k\) and \(n_k\) such that the law of \(\omega_{n_k}\) has total variation distance at most \(2^{-k}\) from \(\free{D_{n_k}}\), and such that \(\delta_{n_k}\le\varepsilon_k\) and with probability at least \(1-2^{-k}\) the event \(\cG_{n_k}\) occurs and the following holds.
\begin{enumerate}[label=(\roman*)]
\item The matching distance of the plane loops and the whole-plane \(\CLE_\kappa\) is less than \(\varepsilon_k\).
\item \(|f_k(z)-z|\le\varepsilon_k\) and \(|f_k^{-1}(z)-z|\le\varepsilon_k\) for \(z\in K_{1-\varepsilon_k}\).
\item \(\omega_{n_k}\) agrees with the configuration on \(A_{n_k}\) on all edges in \(K_{1-\varepsilon_k}\), up to the translation in Lemma~\ref{le:cut}.
\item If the \(j\)-th largest loop of \(\Gamma^{(k)}\) meets \(\partial D\) and \(j\le k\), then the loop matched to its image under \(f_k\) is the outer boundary of a cluster of the configuration on \(A_{n_k}\).
\end{enumerate}
Here (ii) holds by Lemma~\ref{le:kernel} for small \(\sigma_k\), and (iv) by Lemma~\ref{le:collar} for large \(n_k\).

Mark the loops of \(\Gamma^{(k)}\) which meet \(\partial D\), and give them the orientation defined above. We regard \(\Gamma^{(k)}\) as a random collection of loops with these marks and orientations, where a matching has to respect them. Its law does not depend on \(k\). So the pairs of \(\Gamma^{(k)}\) and the collection of the loops of \(\omega_{n_k}\) are tight. By Skorokhod's theorem we can assume, for a further subsequence, that both converge almost surely. The other variables are drawn from their conditional laws. By the Borel--Cantelli lemma \(\cG_{n_k}\) and (i)--(iv) hold for all large \(k\), almost surely. The limit \(\Gamma\) of \(\Gamma^{(k)}\) has the same law as each \(\Gamma^{(k)}\). So almost surely its marked loops are those which meet \(\partial D\), with the orientation defined above.

The law of \(\omega_{n_k}\) differs from \(\free{D_{n_k}}\) by at most \(2^{-k}\) in total variation. So the results of Section~\ref{sec:wall} hold for the loops of \(\omega_{n_k}\), and it is enough to find the limit of these loops. By Proposition~\ref{pr:contact} we can assume, for a further subsequence, that their flag times converge almost surely.

Let \(b_1,b_2,\dots\) be the loops of \(\Gamma\), and \(a_1,a_2,\dots\) the loops of the limit \(\tilde\Gamma\) of the loops of \(\omega_{n_k}\). All are parametrized without intervals of constancy. Let \(A_{k,i}\to a_i\) be loops of \(\omega_{n_k}\) as in Section~\ref{sec:wall}. Let \(B_{k,j}\) be the loop of the plane model which is matched in (i) to the image under \(f_k\) of the loop of \(\Gamma^{(k)}\) that converges to \(b_j\), translated as in (iii). It exists for large \(k\). It is a loop of the configuration on \(A_{n_k}\): since \(b_j\) has a point in \(D\), by (i) and (ii) the matched loop has a point near it, which is in \(V_{-2\sigma_k}\) for large \(k\) and so inside \(L_{n_k}\), and the two loops are disjoint.

\begin{lemma}\label{le:props}
With suitable parametrizations the following holds almost surely.
\begin{enumerate}[label=(\alph*)]
\item Let \(t_k\to t\). If \(b_j(t)\in D\), then \(B_{k,j}(t_k)\to b_j(t)\). If \(B_{k,j}(t_k)\to y\in D\), then \(b_j(t)=y\). The same holds for \(A_{k,i}\) and \(a_i\).
\item For every compact \(K\subset D\) and \(d>0\) there is \(J\) such that for large \(k\) every arc in \(K\) of diameter at least \(d\) of a loop of \(\omega_{n_k}\), or of a loop of the configuration on \(A_{n_k}\), belongs to one of the loops \(A_{k,i}\), \(i\le J\), or \(B_{k,j}\), \(j\le J\), respectively.
\item If \(a_i\) meets \(\partial D\) and is oriented as the limit of positively oriented loops, then its orientation agrees with that of \(A_{k,i}\) for large \(k\). The same holds for \(b_j\) and \(B_{k,j}\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For \(A_{k,i}\) this is clear from uniform convergence. Let \(b^{(k)}\) be the loop of \(\Gamma^{(k)}\) that converges to \(b_j\), with a parametrization such that this convergence is uniform. We can parametrize \(B_{k,j}\) such that \(\sup_t|B_{k,j}(t)-f_k(b^{(k)}(t))|\le C\varepsilon_k\), where \(C\) accounts for the spherical metric in (i) and the translation. If \(b_j(t)\in D\), then \(b^{(k)}(t_k)\to b_j(t)\) and by (ii) \(f_k(b^{(k)}(t_k))\to b_j(t)\). If \(B_{k,j}(t_k)\to y\in D\), then \(f_k(b^{(k)}(t_k))\to y\). For large \(k\) this point is not on the boundary of \(f_k(D)\), which is outside \(V_{-2\sigma_k}\). So \(b^{(k)}(t_k)\in D\), and by (ii) it converges to \(y\).

(b) For \(\omega_{n_k}\) this follows from the convergence of the loops, since finitely many \(a_i\) have diameter at least \(d/2\). A loop of the configuration on \(A_{n_k}\) which contains an arc as in (b) is matched to a loop of the whole-plane \(\CLE_\kappa\) with a point in \(f_k(D)\), so to \(f_k\circ b\) with \(b\in\Gamma^{(k)}\). By (ii) the diameter of \(b\) is at least \(d/2\) for large \(k\). For large \(k\) all such loops are among those that converge to one of finitely many \(b_j\).

(c) If \(a_i\) meets \(\partial D\), then \(A_{k,i}\) is an outer boundary by Proposition~\ref{pr:contact}, and its orientation with the cluster on the left is positive. Let \(b_j\) meet \(\partial D\), and let \(b^{(k)}\) be as in (a). For large \(k\) \(b^{(k)}\) is marked and its rank in the order of the diameters is at most \(k\). So by (iv) \(B_{k,j}\) is an outer boundary, up to the translation, and its orientation with the cluster on the left is the positive one. Let \(z\in D\) be surrounded by \(b_j\). For large \(k\) \(b^{(k)}\) has winding number \(1\) around \(z\), and so has \(f_k\circ b^{(k)}\) around \(f_k(z)\), as in the proof of Lemma~\ref{le:collar}. By (a) the loops \(B_{k,j}\) stay away from \(z\), and \(f_k(z)\to z\). So \(B_{k,j}\), with the parametrization in (a), has winding number \(1\) around \(z\) for large \(k\).
\end{proof}

We orient the loops \(a_i\) and \(b_j\) which do not meet \(\partial D\) as limits of the orientations of \(A_{k,i}\) and \(B_{k,j}\), after passing to a further subsequence. So we can assume that all \(A_{k,i}\) and \(B_{k,j}\) have the adjacent open cluster on their left. This subsequence, and those in the proof of Proposition~\ref{pr:times}, can depend on the realization. This does no harm. They are used only to show that \(\tilde\Gamma=\Gamma\) almost surely, and this statement does not involve a subsequence. No probabilities are estimated along them.

\subsection{Interior times}

Let \(\mathcal I_a\) be the set of all pairs \((i,t)\) with \(a_i(t)\in D\), an open subset of a disjoint union of circles, and define \(\mathcal I_b\) in the same way for the loops \(b_j\). We write \(a(\iota)=a_i(t)\) for \(\iota=(i,t)\).

\begin{proposition}\label{pr:times}
Almost surely there is a homeomorphism \(\Theta\colon\mathcal I_a\to\mathcal I_b\) which preserves the orientation and satisfies \(b\circ\Theta=a\).
\end{proposition}

\begin{proof}
Let \(I\) be a closed interval in \(\mathcal I_a\) with rational endpoints, in the \(i\)-th circle. Then \(a_i(I)\) is contained in the interior of a compact set \(K\subset D\), and has positive diameter. By (iii) and Lemma~\ref{le:props}(b), for large \(k\) the arc \(A_{k,i}(I)\) is an arc of a loop \(B_{k,j}\) with \(j\le J\). So there is an increasing homeomorphism \(\theta_k\) from \(I\) onto an interval of the \(j\)-th circle with \(A_{k,i}=B_{k,j}\circ\theta_k\) on \(I\). We lift \(\theta_k\) to a map into an interval of length \(2\) in the line. By Helly's theorem we can pass to a subsequence such that \(j\) does not depend on \(k\) and \(\theta_k\) converges, at all points of \(I\), to a nondecreasing map \(\theta\). By Lemma~\ref{le:props}(a) \(b_j(\theta(t))=a_i(t)\) for \(t\in I\). Since \(a_i\) is not constant on any interval, \(\theta\) is strictly increasing. If \(\theta\) had a jump at \(t\), then for all \(t'\) inside the jump \(\theta_k^{-1}(t')\to t\) and \(B_{k,j}(t')=A_{k,i}(\theta_k^{-1}(t'))\to a_i(t)\). Then \(b_j\) would be constant on an interval, by Lemma~\ref{le:props}(a). So \(\theta\) is continuous, and as a map into the circle it is a local homeomorphism.

Choose the subsequence for all such \(I\) simultaneously. The discrete loops are simple and disjoint, so for overlapping intervals the maps \(\theta_k\) agree on the intersection. So the maps \(\theta\) fit together to a map \(\Theta\colon\mathcal I_a\to\mathcal I_b\), which is a local homeomorphism, preserves the orientation, and satisfies \(b\circ\Theta=a\). Exchange the roles of the two sides, for a further subsequence, to get a map \(\Psi\colon\mathcal I_b\to\mathcal I_a\) with the same properties. If \(\Theta(\iota)=\iota'\), then \(\iota'\) is the limit of the times \(\theta_k(\iota)\), and the maps which converge to \(\Psi\) near \(\iota'\) are inverse to \(\theta_k\). They converge uniformly, being monotone with a continuous limit. So \(\Psi(\iota')=\iota\). Hence \(\Psi\circ\Theta\) is the identity, and by symmetry so is \(\Theta\circ\Psi\).
\end{proof}

\section{Recovering the loops from their excursions}\label{sec:glue}

The components of \(\mathcal I_a\) are full circles, for the loops \(a_i\) contained in \(D\), and open intervals. The restriction of \(a_i\) to a component of the second kind is an \emph{excursion}. It is a directed curve in \(D\) which starts and ends on \(\partial D\). By Proposition~\ref{pr:times} the loops of \(\tilde\Gamma\) and \(\Gamma\) contained in \(D\) are the same, with multiplicity, and the excursions of the loops of \(\tilde\Gamma\) and \(\Gamma\) are the same directed curves. It remains to see which excursions belong to the same loop. The directions of the excursions are used for this.

Both collections have the following properties, almost surely.
\begin{enumerate}[label=(G\arabic*)]
\item\label{G:arc} No loop contains an arc of \(\partial D\). For \(\tilde\Gamma\) this is \eqref{eq:noarc}, for \(\Gamma\) it is Lemma~\ref{le:cle}.
\item\label{G:once} Each point of \(\partial D\) is visited at most once, by Proposition~\ref{pr:once} and \ref{C:once}.
\item\label{G:jordan} Every finite list of loops is a uniform limit of disjoint simple loops in \(D\), which are positively oriented for the loops that meet \(\partial D\).
\end{enumerate}
For \(\Gamma\), \ref{G:jordan} follows from Lemma~\ref{le:collar}. For \(\tilde\Gamma\) the loops \(A_{k,i}\) can leave \(D\). Let \(\Phi\) be a homeomorphism of the plane that maps \(D\) onto \(\Disk\) and preserves the orientation. For suitable \(\eta_k\to0\) the loops \(\Phi^{-1}((1-\eta_k)\Phi(A_{k,i}))\) are in \(D\), and they converge to \(a_i\).

For a loop \(a\) that meets \(\partial D\) let \(\partial_a=a\cap\partial D\). By \ref{G:once} and \ref{G:arc} the set of times at which \(a\) is on \(\partial D\) is homeomorphic to \(\partial_a\), and it is closed with empty interior.

\begin{lemma}\label{le:order}
\begin{enumerate}[label=(\alph*)]
\item If a loop \(a\) visits the points \(x_1,x_2,x_3\in\partial D\) in this cyclic order, they are in counterclockwise order on \(\partial D\).
\item If \(a\) and \(a'\) are different loops which meet \(\partial D\), then \(\partial_{a'}\) is contained in one component of \(\partial D\setminus\partial_a\).
\end{enumerate}
\end{lemma}

\begin{proof}
By applying \(\Phi\) we can assume that \(D=\Disk\).

(a) Let \(c_m\to a\) be positively oriented simple loops in \(\Disk\), and \(a(t_i)=x_i\). Choose disjoint time intervals \(T_i\ni t_i\) and then \(r>0\) such that the disks \(B(x_i,r)\) are disjoint and \(a\) is in the closure of \(B(x_i,r)\) only at times in \(T_i\). This is possible by \ref{G:once}. For large \(m\) let \(y_i\) be the first point of \(c_m\) on the segment from \(x_i\) to \(c_m(t_i)\). It is visited by \(c_m\) at a time in \(T_i\). The three segments \([x_i,y_i]\) are disjoint and join the unit circle to \(c_m\) in the closed annulus between them. So the cyclic order of \(y_1,y_2,y_3\) on \(c_m\) is that of \(x_1,x_2,x_3\) on the circle.

(b) By \ref{G:once} \(\partial_a\) and \(\partial_{a'}\) are disjoint. If the claim is wrong, there are \(x_1,x_2\in\partial_a\) and \(x_1',x_2'\in\partial_{a'}\) such that \(x'_1\) and \(x'_2\) are in different components of \(\partial\Disk\setminus\{x_1,x_2\}\). Take disjoint simple loops \(c_m\to a\) and \(c_m'\to a'\), and segments as in (a), with \(r\) so small that \(a'\) does not meet the disks around \(x_1,x_2\) and \(a\) does not meet the disks around \(x_1',x_2'\). Then \(x_1\) and \(x_2\) are joined in the closed disk by two segments and an arc of \(c_m\), and \(x_1'\) and \(x_2'\) by two segments and an arc of \(c_m'\). These two connections are disjoint, a contradiction.
\end{proof}

Let \(a\) be a loop with at least two points on \(\partial D\). For an excursion \(e\) of \(a\) from \(x\) to \(y\) we have \(x\ne y\) by \ref{G:once}. Let \(I(e)\) be the open arc of \(\partial D\) from \(x\) to \(y\) in counterclockwise direction. By Lemma~\ref{le:order}(a) the arcs \(I(e)\), for the excursions \(e\) of \(a\), are exactly the components of \(\partial D\setminus\partial_a\), and the cyclic order of the excursions on \(a\) is the counterclockwise order of these arcs.

\begin{lemma}\label{le:rule}
Let \(e\) be an excursion of \(a\) with different endpoints. Among all excursions \(e'\) of the collection which have different endpoints and satisfy \(I(e')\cap I(e)=\emptyset\), those for which \(I(e')\) is maximal with respect to inclusion are exactly the excursions of \(a\) other than \(e\).
\end{lemma}

\begin{proof}
Let \(a'\ne a\) be a loop with at least two points on \(\partial D\). By Lemma~\ref{le:order}(b) \(\partial_{a'}\) is a compact subset of a component \(J\) of \(\partial D\setminus\partial_a\). One component \(J'\) of \(\partial D\setminus\partial_{a'}\) contains \(\partial D\setminus J\), and the others are strictly contained in \(J\). The arc \(J'\) meets \(I(e)\): if \(J\ne I(e)\) it contains \(I(e)\), and if \(J=I(e)\) it contains points of \(J\) near its ends, because \(\partial_{a'}\) is compact. So if an excursion \(e'\) of \(a'\) satisfies \(I(e')\cap I(e)=\emptyset\), then \(J\ne I(e)\) and \(I(e')\) is strictly contained in \(J\), which is itself the arc of an excursion of \(a\). The arcs of the excursions of \(a\) are disjoint. The claim follows. By \ref{G:once} an excursion is determined by its arc.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
We continue with the coupling in Section~\ref{sec:couple}. Let \(a\) be a loop of \(\tilde\Gamma\) which meets \(\partial D\). If \(a\) has only one point on \(\partial D\), it has one excursion, whose endpoints agree. By Proposition~\ref{pr:times} this is an excursion of a loop \(b\) of \(\Gamma\), and by \ref{G:once} \(b\) has no other visit to \(\partial D\). So \(a=b\). If \(a\) has at least two points on \(\partial D\), let \(e\) be one of its excursions, and \(b\) the loop of \(\Gamma\) to which the same excursion belongs. The rule in Lemma~\ref{le:rule} uses only the collection of all directed excursions, which is the same for \(\tilde\Gamma\) and \(\Gamma\). So \(a\) and \(b\) have the same excursions, in the same cyclic order. Hence \(\Theta\) maps the times at which \(a\) is in \(D\) onto those at which \(b\) is in \(D\), and preserves the cyclic order. These sets are dense in the two circles. So the map extends to a homeomorphism of the circles, and \(a=b\) as loops by continuity. Different loops \(a\) give different loops \(b\), and all loops of \(\Gamma\) occur, by symmetry.

So \(\tilde\Gamma=\Gamma\) almost surely. By Proposition~\ref{pr:contact}, \(A_{k,i}\in\Gb_{n_k}\) for large \(k\) if and only if \(a_i\) meets \(\partial D\). So the pair \((\Gamma_{n_k}\setminus\Gb_{n_k},\Gb_{n_k})\) converges to \((\Gamma\setminus\Gb,\Gb)\). Every subsequence has a further subsequence with this limit.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:touch}]
Realize the convergence in Theorem~\ref{th:main} almost surely. The outermost loop \(\ell_1\) of \(\Gamma\) around \(o\) is approximated by loops \(\ell_{1,n}\) of \(\Gamma_n\), which surround \(o\) for large \(n\). In particular there is an open cluster that surrounds \(o\), with probability tending to \(1\). If other loops of \(\Gamma_n\) surrounded \(\ell_{1,n}\) for infinitely many \(n\), a limit of them would be a loop of \(\Gamma\) around \(o\) that is not surrounded by \(\ell_1\), as in Section~\ref{sec:cut}. So for large \(n\) \(\ell_{1,n}\) is the outermost loop around \(o\), and it is the outer boundary of the outermost open cluster that surrounds \(o\). By \eqref{eq:flag} the cluster contains a vertex of \(\lambda_n\) if and only if \(\ell_{1,n}\in\Gb_n\), for large \(n\) if and only if \(\ell_1\) meets \(\partial D\). The probability of this is \eqref{eq:touch} by \cite[Theorem~1.1]{ASYZ}.
\end{proof}

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}